\documentclass[12pt]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage[top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage{enumitem,booktabs,needspace}
\usepackage[backend=biber,style=alphabetic,sorting=nyt,maxnames=99,
            giveninits=true,doi=true,url=false,isbn=false,eprint=true]{biblatex}
\usepackage[affil-it]{authblk}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\hypersetup{pdftitle={Higher homotopy of stable theories and their condensed classifying spaces},
            pdfauthor={Zhenyu Sun},bookmarksnumbered=true}
\usepackage{microtype}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Mod}{\operatorname{Mod}}
\newcommand{\acl}{\operatorname{acl}^{\mathrm{eq}}}
\newcommand{\dcl}{\operatorname{dcl}^{\mathrm{eq}}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Map}{\operatorname{Map}}
\newcommand{\Gal}{\operatorname{Gal}_{\mathrm L}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\cB}{\mathcal B}
\newcommand{\cC}{\mathcal C}
\newcommand{\cF}{\mathcal F}
\newcommand{\cP}{\mathcal P}
\newcommand{\cts}{\operatorname{Cont}}
\newcommand{\hocolim}{\operatorname*{hocolim}}
\newcommand{\sk}{\operatorname{sk}}
\newcommand{\cs}{\operatorname{cosk}}
\newcommand{\ff}[1]{\left\|#1\right\|}
\newcommand{\ul}[1]{\underline{#1}}
\newcommand{\eqtag}{\mathrm{eq}}
\newcommand{\TG}{T_G}
\newcommand{\oo}{\varnothing}

\newcommand{\ind}{\mathrel{\perp\mkern-10mu\perp}}
\newcommand{\tp}{\operatorname{tp}}
\newcommand{\frC}{\mathfrak C}
\newcommand{\res}{\operatorname{res}}
\newcommand{\tv}{\subseteq_{\mathrm{TV}}}
\newcommand{\An}{\mathcal S}
\newcommand{\Cond}{\mathcal E}
\newcommand{\Pro}{\operatorname{Pro}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\holim}{\operatorname{holim}}
\newcommand{\colim}{\operatorname{colim}}
\newcommand{\BG}[1]{\mathbf B #1}
\newcommand{\sSet}{\mathrm{sSet}}

\title{Higher homotopy of stable theories\\and their condensed classifying spaces}
\author{Zhenyu Sun}
\date{}
\begin{document}
\maketitle

\begin{abstract}
A pointed connected condensed space arises from the models and elementary
embeddings of a complete stable first-order theory if and only if each
of its homotopy groups is represented by a profinite group.
The least infinite bound on the size of the language is the least infinite
bound on the weights of these groups. We compute the group in degree $n$
by varying one facet of an independent boundary of models. Ultraproducts
detect the topology on the resulting space of types.

Conversely, we realize a simplicial profinite group by finite torsors
over tuples of vertices. Every connected $\pi$-finite space occurs in
a finite language under total categoricity. In the pure vertex construction,
the generic vertex detects higher uniqueness and amalgamation for
all closed independent diagrams. For every set $J$ of integers at least two,
we give a totally categorical theory in which, for $m\ge3$,
$m$-uniqueness fails exactly when $m-1\in J$ and $m$-amalgamation
fails exactly when $m-2\in J$.
Over the smallest algebraically closed base the homology of the vertex
type is the integral homology of the universal cover. After nonforking
extension to any strictly larger algebraically closed base it vanishes
in positive degrees. Finally, the topology on the image of the
Whitehead pairing distinguishes
continuum many condensed classifying spaces with the same ordinary
homotopy type and isomorphic profinite homotopy groups in every degree.
\end{abstract}

\begingroup
\small
\tableofcontents
\endgroup
\clearpage

\section{Introduction}\label{sec:intro}

Let $T$ be a complete first-order theory. A path between vertices in
the classifying space $B_T$ of its category of models is represented,
up to homotopy, by a zigzag of elementary embeddings. Campion, Cousins
and Ye \cite[Theorem~3.4 of the preprint]{CCY} identified the group of loops with the
Lascar group of $T$. When $T$ is stable this group has a familiar
description. It acts faithfully on the algebraic imaginaries over the
empty set, and the pointwise stabilizers of finite tuples form a basis
at the identity.

What plays the role of an algebraic imaginary for a two-sphere?
Consider a connected groupoid with infinitely many objects and two
arrows between each ordered pair. Take three distinct objects $a,b,c$.
The two arrows from $a$ to $b$ are conjugate over their endpoints.
Once we specify arrows from $a$ to $c$ and from $c$ to $b$, their
composite distinguishes one of the two. This discrepancy between
algebraic and definable closure persists if we replace each object
by an independent model. It accounts for a group of order two in
degree two.

Two features of this example persist in higher degrees. We can hold
all but one facet of a boundary fixed and ask how the remaining facet
can be attached. Each answer is a complete type. Moreover, one formula
at a time suffices to distinguish different answers. This gives a
topology on the group of spheres. To recover it from the category of
models we allow a family of models to vary over a compact parameter
space.

\subsection{The invariant and its range}

Write $\cC=\Mod(T)$ for the category with elementary embeddings and
$B\cC$ for the realization of its nerve, so that $B_T=B\cC$.
We work with classical first-order logic, allowing several sorts.
Let $T^{\rm mor}$ be the Boolean Morleyization, with predicates naming
each formula and its complement, including the complement of equality.
We impose the coherent axioms for complementary predicates, conjunction,
disjunction and existential quantification, and assert the predicates
for sentences of $T$. For an extremally disconnected compact
Hausdorff space $S$, abbreviated to ED space, put
\begin{equation}\label{eq:invariant}
  \cB_T(S)=B\Mod_{T^{\rm mor}}\bigl(\operatorname{Sh}(S;\mathbf{Set})\bigr).
\end{equation}
The objects are models in sheaves of sets. The named predicates make
formula values decidable, and morphisms induce elementary embeddings
on stalks. Inverse image gives the functoriality in $S$. A model $M$
determines a constant family $M_S$ and hence a basepoint. At a point
we recover $\cB_T(*)=B_T$.

We use the category of all points in the sense of
Haine \cite[Example~0.2]{Haine}. Haine \cite[p.~2]{Haine} announces
joint work with Damaj and Zhang on the identification of the condensed
fundamental group with the Lascar group. Mair and Ye \cite[\S9.2]{MY}
propose studying the higher groups as well. The comparison with
coherent points in \cite[Theorem~0.3]{Haine} assumes a spectral
$\infty$-topos. We work directly with \eqref{eq:invariant}.

Fix a Grothendieck universe for languages, models, sets of sections,
ED tests, profinite groups and small diagrams. Take nerves and
realizations in a larger universe. The model categories
may be large relative to the first universe. By a \emph{condensed space}
we mean a functor on the opposite of the category of ED spaces taking
finite disjoint unions to products. Write $\Cond$ for this category,
also called the category of pyknotic spaces with these size conventions
\cite[\S\S2.2, 2.4]{BH}. Limits, realizations and Postnikov truncations
are computed on ED spaces. For realizations this follows since finite
products of spaces commute with geometric realization. In particular
\eqref{eq:invariant} is an object of $\Cond$. An object is connected
when its $\pi_0$ is terminal. Complete theories give connected
objects, as we check in the proof of Corollary~\ref{cor:B}.

Write $\Delta X$ for the constant condensed space on $X$ and $\ul P$
for the condensed set represented by a profinite set $P$, so
$\ul P(S)=\cts(S,P)$. For a simplicial profinite group $G$ we write
\[
  G(S)=\cts(S,G_\bullet),\qquad
  (\BG{G})(S)=B G(S),\qquad BG=B(UG),
\]
where $U$ forgets the topologies and $B$ of a simplicial group denotes
its classifying space. All limits in spaces or in $\Cond$ are homotopy
limits. We specify when we take strict limits of simplicial objects.

A directed poset is understood to be nonempty.
The weight $w(P)$ is the least size of a basis for the topology.
A space is $\pi$-finite if it has finitely many components, all its
homotopy groups are finite and it is truncated in some finite degree.

\begin{theorem}[Classification]\label{th:class}
Let $\kappa$ be an infinite cardinal and let $Y$ be a pointed connected
condensed space. The following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $Y\simeq\cB_T$ for a complete stable theory $T$ in a language
of size at most $\kappa$, counting the sort symbols.
\item For every $n\ge1$, $\pi_nY$ is represented by a profinite group
of weight at most $\kappa$.
\item $Y\simeq\BG{G}$ for a simplicial profinite group $G$ with
$w(G_j)\le\kappa$ in every degree.
\item There is a directed poset $I$ of size at most $\kappa$ and
a diagram of pointed connected $\pi$-finite spaces with
$Y\simeq\lim_{i\in I^{\op}}\Delta Y_i$.
\end{enumerate}
All equivalences can be taken pointed. In \textup{(i)} one sort suffices.
For $\kappa=\aleph_0$ one can take an $\omega$-stable theory in
\textup{(i)} and an inverse sequence in \textup{(iv)}.
\end{theorem}

The theorem tests a given space $Y$. Its fundamental group may act
on the higher groups, and each Postnikov invariant must be retained
when constructing the theory. Kaminski's derived Stone criterion
\cite[Theorems~4.9 and~4.10]{Kaminski} supplies the passage from
\textup{(ii)} to a pro-space without a size bound. Our task on this
side of the classification is to control the size of the presentation
and to realize it by a stable theory. The truncation degrees in
\textup{(iv)} can be unbounded even for $\Delta(\prod_{m\ge2}K(C_2,m))$,
since a limit of $d$-truncated spaces is $d$-truncated.

\begin{theorem}[Homotopy groups of families]\label{th:A}
Let $T$ be stable and $M\models T$. For every $n\ge1$ there is a
profinite group $P_n$ of weight at most $|L(T)|+\aleph_0$ such that
evaluation at points induces natural group isomorphisms
\begin{equation}\label{eq:main}
    \pi_n(\cB_T(S),M_S)\ \cong\ \cts(S,P_n).
\end{equation}
The pointed invariant determines $P_n$ up to topological isomorphism.
\end{theorem}

The group $P_n$ is abelian for $n\ge2$. For a choice of independent
boundary specified in Section~\ref{sec:stone}, let $U$ be the union of
the proper faces of one facet and $R$ the union of the other facets.
In Theorem~\ref{th:group} we obtain
\begin{equation}\label{eq:introgroup}
                P_n\cong\Aut\bigl(\acl(U)\cap\dcl(R)/U\bigr).
\end{equation}
Here and below closures include imaginaries and automorphisms of small
sets are elementary permutations. In degree one $U=\oo$ and $R$ is
a model. Thus \eqref{eq:introgroup} recovers the stable Lascar group
\cite{CLPZ}. In degree two the two arrows in our example belong to
the intersection, and exchanging them gives its nontrivial automorphism.

\begin{cor}\label{cor:B}
For every complete stable $T$ there is one simplicial profinite group
$G$ with $w(G_j)\le |L(T)|+\aleph_0$ and an equivalence
\begin{equation}\label{eq:B}
               \cB_T(S)\simeq B\cts(S,G_\bullet)
\end{equation}
natural in all ED spaces $S$.
\end{cor}
\begin{proof}
Apply Theorem~\ref{th:class} with $Y=\cB_T$. For connectedness,
on $\beta D$ for a discrete set $D$, Lemma~\ref{lem:beta} identifies
our space with $B(\cC^D)$, which is connected by joint embedding
in each coordinate. Every ED space is a retract of such a
compactification by Gleason's theorem \cite{Gleason}.
\end{proof}

\begin{cor}\label{cor:card}
For stable $T$ each infinite group $\pi_n B_T$, $n\ge1$, has
cardinality at least $2^{\aleph_0}$, with equality for a countable
language.
\end{cor}
\begin{proof}
An infinite compact group has no isolated points. Starting with the
whole group, choose recursively two nonempty open subsets with disjoint
closures inside each preceding open set. Compactness gives distinct
points along distinct infinite branches. A countable basis gives the
opposite bound in the countable case.
\end{proof}

For the theory of dense cyclic orders Campion and Ye
\cite[Corollary~2.8]{CY} obtained $\mathbb{CP}^{\infty}$.
Its second homotopy group is $\Z$, so this space lies outside the
stable range. Every finite abelian group occurs in degree two even
under total categoricity.

\subsection{How the two constructions meet}

The passage from a theory to a group starts with independent diagrams
of models. In Section~\ref{sec:ind} we prove that a horn determines
one joint type. This is where stability enters. A boundary can carry
several joint types, and in Section~\ref{sec:stone} these types
parametrize based homotopy classes. In order to read their ultrafilter
limits from families we prove a separate comparison
$B(\cC^D)\simeq(B\cC)^D$ for arbitrary sets $D$. The group law in
\eqref{eq:introgroup} follows by changing a common facet on both
halves of a sphere.

In the other direction, Kaminski's theorem on the derived Stone
embedding \cite{Kaminski} gives a presentation by $\pi$-finite
spaces. Sections~\ref{sec:limits} and~\ref{sec:strict} replace this
presentation by a single simplicial profinite group, with control of
its weight. Section~\ref{sec:mark} attaches finite torsors to tuples
in an infinite set. Naming vertices makes the classifying space
aspherical. Forgetting the marks assembles these spaces into
\eqref{eq:B} and finishes the proof of Theorem~\ref{th:class}.

The construction also gives a stationary type whose algebraic
closures can serve in place of the models in \eqref{eq:introgroup}.
Its groups $\Gamma_n(p)$ in the sense of Goodrick, Kim and Kolesnikov
\cite{GKK} recover the homotopy groups in degrees $n\ge2$. Section~\ref{sec:homology} explains
why the homology of this type can differ from its groups, even in the
groupoid with two arrows. In the pure vertex construction, a single
vertex in the parameter base suffices to fill all the type boundaries.
Lemma~\ref{lem:support} shows why enlarging the smallest algebraically
closed base always supplies such a vertex. We then
reduce arbitrary closed independent diagrams in this theory to diagrams
with one new vertex at each singleton. Thus a single calculation
gives all degrees in which uniqueness and amalgamation fail for
the theory (Corollary~\ref{cor:patterns}).

Finally, an ordinary homotopy type together with a list of profinite
groups can admit continuum many condensed realizations. We distinguish
them by the topology on the image of the Whitehead pairing
(Corollary~\ref{cor:continuum}).

\section{A sphere in a totally categorical theory}\label{sec:review}

Immediately after Question~0.1, Campion and Ye
\cite[p.~230]{CY} announced a vanishing result for $\pi_2 B_T$
under stability. The following calculation gives counterexamples to
that announcement with the same elementary embeddings as morphisms.
Their theorem on cyclic orders concerns a different theory.

The examples have a precedent in work on homology of types.
Goodrick, Kim and Kolesnikov used connected groupoids and systems
of finite covers to realize profinite abelian groups as $H_2(p)$
\cite[Theorem~5.1 and Lemma~5.2 of the preprint]{GKKtwo}.
Here we compute the entire classifying space of the category of
models and elementary embeddings in the finite case.

\begin{prop}\label{prop:band}
For every finite abelian group $A$ there is a totally categorical
theory $T(A)$ in a finite language with $B_{T(A)}\simeq K(A,2)$.
For $A=C_2=\Z/2$ one may take the theory of connected groupoids
with infinitely many objects and two arrows between every ordered
pair of objects.
\end{prop}
\begin{proof}
Take an infinite set $I$ of objects and arrows $(i,a,j):i\to j$
with $a\in A$. Composition adds labels. Name the translations by
$A$ on each set of arrows with fixed endpoints, leaving the choice of
origin between distinct objects unspecified. When $A=C_2$ the only
nonidentity translation sends an arrow to the other arrow with the
same endpoints and is definable.

Let $T(A)$ be the complete theory of this structure. In any model,
choose an object $o$ and an arrow $t_i:o\to i$ for every $i$.
The identities and the named translations identify $\Aut(o)$ with
$A$. The arrows $t_j a t_i^{-1}$ give the indicated coordinates,
since the compatibility of composition with translations is first
order. Thus there is one model in each infinite cardinality.

An embedding between models consists of an injection $f:I\hookrightarrow J$
and a twist $u:I\to A$ acting by
\[
              (i,a,j)\longmapsto (f(i),a+u(j)-u(i),f(j)).
\]
In fact equivariance forces a translation on each set of arrows, and
composition expresses these translations as differences by using $o$.
The map determines $u$ up to addition of a constant. Every such map is
elementary. For $u=0$, split quantification over arrows into quantification
over endpoints and a finite disjunction over labels. What remains is
pure equality on infinite sets. An arbitrary twist is an automorphism
of the source followed by this embedding. The same translation proves
stability, since an infinite order pattern would restrict to one
with fixed labels on an infinite subsequence.

Let $\mathcal D$ keep the functions $u$ themselves, with composition
$(g,v)(f,u)=(gf,u+v f)$. Adjoining a disjoint infinite set $I_0$ to
each object and extending twists by zero gives an endofunctor receiving
natural maps from the identity and from the constant at $I_0$. Thus
$B\mathcal D$ is contractible.

In degree $k$ the group $A^k$ acts freely on $N_k\mathcal D$ by adding
one constant to each of the $k$ twists. Composition adds adjacent
constants, so this is an action of the simplicial group $N_\bullet A$,
the nerve of the one-object group $A$. The quotient is the nerve of
the category of standard models, which is equivalent to the full
model category. Freeness identifies homotopy orbits
with orbits in each degree. Realizing the bar construction in either
order therefore gives
\[
                 B_{T(A)}\simeq B|N_\bullet A|\simeq K(A,2).\qedhere
\]
\end{proof}

\subsection{Four triangles representing a prescribed class}

We can see every element of $A$ on a sphere with four faces. Choose
one lift $\widehat f$ to $\mathcal D$ of each arrow in the quotient,
using identities for identity arrows. The twist difference
\[
                   c(g,f)=\widehat g\,\widehat f-\widehat{gf}
\]
is constant. Associativity makes $c$ a normalized $2$-cocycle,
and changing the lifts adds a coboundary.

Fix $a\in A$. Choose injections $f_0,f_1:I\to J$ with disjoint
images and zero twists. Let $k_0,k_1:J\to J'$ have the same underlying
bijection to a fresh copy of $J$, with twists $0,w$ respectively,
where $w$ equals $0$ on $f_0(I)$ and $a$ on $f_1(I)$ and is zero
elsewhere. Then $k_0f_i=k_1f_i$ in the quotient. Map a circle of
two edges by $k_0,k_1$. Cone it off from two separate vertices using
the pairs of triangles $(f_i,k_j)$, one cone for each $i$. The two
apices both map to $I$. With the displayed lifts and zero twists for
the composites the oriented sphere has pairing
\[
                 \sum_{i,j=0}^1(-1)^{i+j} c(k_j,f_i)=a.
\]
Evaluation of $c$ on spheres is thus a surjection
$\pi_2 B_{T(A)}\to A$, and Proposition~\ref{prop:band} makes it an
isomorphism by finiteness. In particular the nonzero pairing for
$C_2$ detects a nontrivial sphere directly.

In the groupoid itself the ambiguity concerns a single edge. To use the same idea in higher
dimensions we need to know what the other faces already determine.

\section{Independent diagrams of models}\label{sec:ind}

A triangle of models has three edges, each of which records how two
vertex models sit in a larger one. Suppose two edges are given. They
have a vertex model in common, so stationarity determines their joint
type in an independent amalgam. If we now prescribe the third edge,
its two vertex models must have the joint type already determined by
the first two edges. This is the compatibility we shall use in every
dimension. The common vertex plays the role of a base model even
though we put no model at the empty face of a simplex.

Throughout this section and Section~\ref{sec:stone}, $T$ is complete
and stable, and $\kappa=|L(T)|+\aleph_0$. For each small configuration we choose
a sufficiently saturated and homogeneous monster $\frC$. We use the usual calculus of nonforking
$\ind$ in a stable theory, in particular extension over sets,
symmetry, transitivity, monotonicity, finite character and stationarity
over algebraically closed sets in $T^{\eqtag}$ \cite{Shelah,Forking}.
Algebraic and definable closure include imaginaries. Tuples may be
infinite.

\subsection{The role of a base model}

Let $I$ be a downset in the poset of subsets of a finite set, or in
the poset of its nonempty subsets. A diagram on $I$ assigns a model
$M_s$ to each $s$ and an elementary embedding to each inclusion,
functorially. A realization is a compatible family of elementary
embeddings into $\frC$. We denote the images by the same letters and
write
\[
 M_J=\bigcup_{t\in J}M_t\quad (J\subseteq I),\qquad
 A_s=\bigcup_{t\subsetneq s,\,t\in I}M_t .
\]
We also write $AB$ for the union of sets $A$ and $B$. Fix enumerations
of the abstract models, with separate labels for each occurrence.
The \emph{joint type} of a realization is the complete type over
$\oo$ of all the labelled enumerations together. In particular, it
records coincidences between elements coming from different faces.

A realization is \emph{independent} if, in a linear extension of
the inclusion order,
\begin{equation}\label{eq:ind}
 M_s\ind_{A_s}\bigcup_{t\text{ preceding }s}M_t
 \qquad(s\in I).
\end{equation}
The choice of linear extension is immaterial. For adjacent incomparable
faces $s,t$ let $V$ be the union before the pair. From
$M_t\ind_{A_t} VM_s$ we get $M_s\ind_V M_t$ by base monotonicity
and symmetry. Together with $M_s\ind_{A_s}V$ this gives the condition
for $s$ after $t$, and the condition for $t$ follows by restriction.
Such interchanges connect all linear extensions. In particular a
downset can come first, so restriction to it preserves independence.
Taking all $t$ with $t\not\supseteq s$ before $s$ gives the usual
definition of an independent system when a root is present
\cite[Definition~3.4.6]{Haykazyan}.

Call a diagram \emph{locally independent} if for every $s$ the
subdiagram on the faces contained in $s$ is independent in $M_s$
via the structure maps. This is a condition one can check before
knowing whether the whole diagram has a realization.

Write $A\tv V$ if $A\subseteq V$ and every formula over $A$ with
a tuple of witnesses in $V$ has a tuple of witnesses in $A$. Here
$A$ and $V$ may be unions of models.

\begin{lemma}\label{lem:tvstat}
If $A\tv V$, the type over $A$ of an enumeration of $V$ is stationary.
\end{lemma}

\begin{proof}
Take finite tuples $e,e'$ from $\acl(A)$ conjugate over $A$.
It suffices to use finite tuples since each formula has only
finitely many parameters. If some finite
tuple from $V$ distinguishes them by a formula over $A$, then the
same tuple distinguishes the entries of some pair in the orbit of
$(e,e')$ over $A$. This last condition is a formula over $A$, since
a finite algebraic tuple has finite orbit, isolated over $A$ by
separating its type among the solutions of an algebraic formula. One can use real
representatives for the quantified imaginaries. No tuple in $A$
satisfies the formula, contrary to $A\tv V$.

Consequently the type of the enumeration over $A$ determines its type
over $\acl(A)$. Indeed, in moving one realization to another over
$A$ we can only replace algebraic parameters by conjugates.
Stationarity over $\acl(A)$ and transitivity now give stationarity
over $A$.
\end{proof}

\begin{lemma}[Diagrams with a root]\label{lem:root}
Assume $\oo\in I$, so that $M_\oo$ is a model.
Every locally independent diagram on $I$ admits an independent
realization, unique in joint type. In such a realization, for any
set of vertices $E$ we have
\[
             M_{\{t\in I:t\subseteq E\}}\tv M_I .
\]
\end{lemma}

\begin{proof}
The last assertion is the finite Tarski--Vaught property of independent
systems \cite[XII.2.3(2)]{Shelah}, also stated in
\cite[Lemma~3.4.9]{Haykazyan}. We prove the two assertions together
to specify exactly where we need a model at the root. Induct on $|I|$,
starting with the root alone.

\smallskip
\noindent\emph{Adding a maximal face.}
Remove a maximal $s\ne\oo$ and independently realize
$I'=I\setminus\{s\}$. Write $V=M_{I'}$ and $A=A_s$. The proper faces
of $s$ have the same joint type here as in $M_s$, by uniqueness for
that smaller diagram. We may therefore place $M_s$ over $A$ and
extend its type over $A$ without forking to $V$.

For uniqueness apply the Tarski--Vaught assertion on $I'$ with
$E=s$. It gives $A\tv V$. Thus it is the type of the \emph{old}
union $V$ over $A$ that is stationary, by Lemma~\ref{lem:tvstat}.
After identifying the two copies of $M_s$ in any two realizations,
the types of $V$ over $M_s$ agree by symmetry and stationarity.
This proves uniqueness at the current size. The type of $M_s$ over
$A$ need not be stationary.

\smallskip
\noindent\emph{Deleting a vertex.}
For the second assertion it suffices to remove one vertex $v$ and
iterate. Let $J=\{t\in I:v\notin t\}$. We shall copy all the faces
containing $v$ into elementary extensions of the retained models,
keeping the original $J$-diagram fixed. In a model containing the
system name each $M_t$, $t\in J$, by predicates, one per sort.
We take successive ultrapowers of this expanded model and identify
old elements with their diagonal images. The predicates continue
to name nested elementary submodels in the original language.

Process the deleted faces $r\cup\{v\}$ in inclusion order. We place
a copy of each such model in the current predicate for $M_r$,
beginning with $M_{\{v\}}$ in the predicate for $M_\oo$.
At a given step let $N$ be the model named by the predicate for $M_r$.
The union $A$ of the proper faces already placed lies in $N$ by
nesting. Its labelled type is the required one by uniqueness for
the smaller boundary diagram. Extend the prescribed type of the new
enumeration over $A$ without forking to $N$.

This type over $N$ is finitely satisfiable in $N$ by elementarity.
Realize it in an ultrapower of $N$ and take the same ultrapower of
the expanded ambient model. Over the previous ambient model the
new enumeration has a type in the original language finitely
satisfiable in $N$, as one sees by taking a coordinate for each
finite conjunction. Hence the enumeration is independent of the
previous ambient model over $N$, and by transitivity independent
of its predecessors over $A$. This maintains \eqref{eq:ind} at
every step.

By the uniqueness just proved, the resulting diagram has the original
joint type. Any witnesses from $M_I$ to a formula over $M_J$ have
therefore been copied into the retained predicates, with the parameters
fixed. The assertion that such witnesses exist in those predicates
is first order in the expanded language. By elementarity of the
diagonal maps it holds in the original expansion. This proves
$M_J\tv M_I$ and completes the induction.
\end{proof}

\subsection{The type of a horn}\label{sec:horn}

Choose a skeleton of the models of total size at most $\kappa$,
including a chosen base model $M$ of that size. In constructing
simplices we call such models small. We may always move a small model
to the skeleton by transporting the maps incident with it.

Let $X_m$ consist of the independent diagrams of small models on the
nonempty subsets of $[m]=\{0,\ldots,m\}$, including the top model,
in which we test independence. Restriction and order-preserving
relabelling make $X$ a semisimplicial set. It has no prescribed
degeneracies. An $m$-horn consists of all the nonempty proper faces
except one facet $F=[m]\setminus\{i\}$.

\begin{lemma}\label{lem:horn}
Every $m$-horn of $X$, $m\ge1$, has an independent realization
unique in joint type. A prescribed missing facet with the given
proper faces completes the horn to a simplex precisely when those
proper faces have the same joint type inside the facet as in the
horn. In particular every horn has a filler.
\end{lemma}

\begin{proof}
All the maximal faces of the horn contain $i$. Keep only the models
\[
            N_r=M_{r\cup\{i\}}\qquad(r\subsetneq F).
\]
Now we have a root $N_\oo=M_{\{i\}}$. To apply Lemma~\ref{lem:root}
we must compare independence before and after discarding the other
faces.

For $\oo\ne r\subsetneq F$ put
\[
 C_r=\bigcup_{t\subsetneq r}N_t,\qquad
 U_r=\bigcup_{\oo\ne t\subsetneq r}M_t .
\]
Start with $N_\oo$ and take successive pairs $(M_r,N_r)$ in inclusion
order of $r$. The union $V$ before a pair is the union of the preceding
$N$'s, and $U_r\subseteq C_r\subseteq V$. In this order the two
conditions are
\[
      M_r\ind_{U_r}V,\qquad N_r\ind_{C_rM_r}VM_r .
\]
The first gives $M_r\ind_{C_r}V$. Combining it with the second by
symmetry and transitivity gives $N_r\ind_{C_r}V$. This computation
inside each $N_a$ proves local independence of the rooted diagram.
It also applies in any independent realization of the horn.

Realize the rooted diagram by Lemma~\ref{lem:root} and restore each
$M_r$ by its map into $N_r$. The incidence maps agree by the horn
identities. We have $N_r\ind_{C_r}V$, and inside $N_r$ we can put
all faces contributing to $C_r$ before $M_r$. Local independence
therefore gives $M_r\ind_{U_r}C_r$. Restriction and transitivity
give the first condition of the display. The second follows from
$N_r\ind_{C_r}V$ by symmetry and base monotonicity, since
$M_r\subseteq N_r$. Thus we have an independent realization.
Its joint type is unique because the rooted diagram determines
all the discarded labels.

Place $M_F$ last among the facets. We can identify its proper faces
with the corresponding faces in the horn by a partial elementary
map exactly when the indicated types agree. In that case extend
the type of the enumeration of $M_F$ over those faces without
forking to the horn. If $M_F$ was unspecified, first choose any
small elementary model containing its proper faces and use the same
extension. A small elementary model containing the resulting boundary
exists by downward L\"owenheim--Skolem and serves as the top. Its
condition in \eqref{eq:ind} is automatic. For $m=1$ the missing
facet is a vertex and the extension is over $\oo$.
\end{proof}

The theorem of Rourke and Sanderson, in the form proved by McClure
\cite[Theorem~1.2]{McClure}, allows us to choose degeneracies making
$X$ a Kan complex $X^+$. Repeating a vertex with the same image in
the top would usually violate independence. We use only the simplicial
identities of the chosen operators and make the same choice in each
factor of a power.

Write $\ff{X}$ for realization with only the face identifications.
The quotient $\ff{X}\to |X^+|$ is a weak equivalence. For any
simplicial set the analogous assertion follows by skeletal induction
and gluing along subcomplexes. Restriction to the injective maps
preserves the skeletal pushouts and their colimit degreewise.
For a representable the face-only
realization contracts by prepending the least vertex to a weakly
increasing string of vertices.

\subsection{Comparison with the category of models}\label{sec:comp}

We want a sphere in $B_T$ to be representable by a diagram of fixed
finite shape. For a family indexed by a discrete set $D$, we want
that same shape to work at every $d\in D$. This requires a comparison
for arbitrary powers. Although the nerve preserves products, realization
need not preserve an infinite product of nerves.

Let $\cF(Y)$ be the category of simplices of a semisimplicial set $Y$.
A morphism is an order-preserving injection exhibiting its source as
a face of its target, with different occurrences distinguished.
Barycentric subdivision identifies $B\cF(Y)$ with $\ff{Y}$. A simplex
of $X^D$ is a tuple of simplices of the same dimension. Taking their
top models, with the structure embeddings for face maps, defines
\[
                 t_D:\cF(X^D)\longrightarrow\cC^D ,
                 \qquad \cC=\Mod(T).
\]

\begin{prop}\label{prop:compare}
For every set $D$, the functor $t_D$ induces a weak equivalence
on classifying spaces. So does the canonical map
\[
                   B(\cC^D)\longrightarrow (B\cC)^D .
\]
\end{prop}

\begin{proof}
We compare both categories with a category in which each top model
comes with an embedding into a saturated model.

\smallskip
\noindent\emph{Saturated targets.}
Let $\mathcal S_{\rm sat}$ be the full subcategory of
$\kappa^+$-saturated models. There is a functor
$L:\cC\to\mathcal S_{\rm sat}$ with a natural elementary embedding
$\eta_A:A\to L(A)$. To construct it, fix an ultrafilter on the finite
subsets of $\kappa$ containing each set
$\{u:\alpha\in u\}$, $\alpha<\kappa$. The diagonal ultrapower realizes
every one-variable type over at most $\kappa$ parameters from the
original model. Index the formulas by $\kappa$, allowing repetitions,
and at $u$ choose a witness to the conjunction indexed by $u$.
Iterate this ultrapower through $\kappa^+$ stages, taking elementary
chain colimits at limits. Regularity places any set of at most
$\kappa$ parameters in an earlier stage. Only the verification of
saturation uses the chosen witnesses. The construction itself is
functorial.

Apply $L$ coordinatewise. Naturality of $\eta$ on both categories
shows that the inclusion $i:\mathcal S_{\rm sat}^D\to\cC^D$ induces
a homotopy equivalence. For each $A\in\cC^D$, the comma category
$(A\downarrow i)$ also has contractible nerve. Indeed, its endofunctor
sending $f:A\to N$ to $L(f)\eta_A:A\to L(N)$ receives natural
transformations from the identity and from the constant functor
at $\eta_A$.

\smallskip
\noindent\emph{Cones inside a saturated target.}
Fix $N\in\mathcal S_{\rm sat}^D$. The category $(t_D\downarrow N)$
is the face category of a semisimplicial set whose simplices are
marked by embeddings of the tops into $N$. Every finite subcomplex
of this set admits a cone in the set, in the sense that its inclusion
extends across the cone. The extension need not be injective.
We construct it on each finite coordinate
projection, always adjoining the new vertex last. For this construction
$N$ denotes a single saturated target. If necessary take a larger
monster containing it.

First suppose that no model of $T$ consists entirely of elements
algebraic over $\oo$. In a marked simplex distinct vertices have
distinct images in $N$. Equality of two images would make a model
independent from itself over $\oo$, forcing all its elements to be
algebraic. Thus two different subsets of the vertices of a single
marked simplex give different marked faces.

Choose a small model in $N$ independent over $\oo$ of the union
of all the old images. This is the cone vertex. In order of increasing
dimension, form the cone on each marked simplex $\sigma$. Its boundary
in $N$ consists of the old top and the cone faces already chosen on
the proper faces of $\sigma$, including the new vertex. Take a small
elementary model containing the boundary in the monster. Extend its
type over the boundary without forking to the union of all old images
and previous choices, and realize the extension in $N$. Saturation
suffices at each step, since there are at most $\kappa$ parameters
and at most $\kappa$ entries to realize successively. Transport the
model to the skeleton with its marking. Inclusions of images determine
all maps between incident faces.

We make one choice per marked simplex, so shared faces agree.
Within the cone on $\sigma$ take first its old diagram, then the new
vertex, then the mixed faces in the order of construction. No mixed
face is required twice in this order, by the observation about subsets
of vertices. Each independence condition follows by restriction from
the choice of that face.

If there is an entirely algebraic model, its image in $N$ is the
set $A$ of real elements algebraic over $\oo$. Indeed every elementary
submodel contains all such elements, and an elementary embedding
preserves algebraicity. The model embeds in $N$ by saturation since
$|A|\le\kappa$. Use $A$ as the cone vertex and give every mixed face
the same image as its old top. The vertex is independent by algebraicity
and each mixed face is contained in its own boundary union. This
choice works even for repeated marked faces.

The marked set has vertices, and its realization is weakly contractible
because a compact sphere in a CW complex lies in a finite subcomplex.

\smallskip
\noindent\emph{The comparison.}
Consider the projections
\[
 \cF(X^D)\longleftarrow (t_D\downarrow i)
              \longrightarrow\mathcal S_{\rm sat}^D .
\]
The first is a Grothendieck fibration by precomposition and the
second an opfibration by postcomposition. Their fibres are the
comma categories $(t_D(\sigma)\downarrow i)$ and $(t_D\downarrow N)$
just considered. Both projections are weak equivalences by Quillen's
Theorem~A \cite{Quillen}. Indeed for a fibration $p$ the inclusion
of the fibre at $b$ in $(b\downarrow p)$ has a right adjoint given
by cartesian lifting, and dually for an opfibration. The arrows
$t_D(\sigma)\to i(N)$ give a natural transformation between the two
composites into $\cC^D$. This proves the assertion about $t_D$.

These comparisons commute with the coordinate projections. Using
the face-only realization comparison, the assertion about products
reduces to the map
\[
                      |(X^+)^D|\longrightarrow |X^+|^D .
\]
Products of Kan complexes compute products of spaces. In particular
one may choose based simplices and witnesses to their homotopies
coordinatewise. This also covers $D=\oo$, for which the face-only
realization of the terminal semisimplicial set is contractible.
\end{proof}

\subsection{When every boundary can be filled}

Before choosing representatives for individual homotopy classes, we
can characterize vanishing without making any choice of degeneracies
in the statement.

\begin{lemma}\label{lem:fill}
Let $W$ be a connected Kan complex and $d\ge1$. Every map
$\partial\Delta^{d+1}\to W$ extends over $\Delta^{d+1}$ if and only
if $\pi_d W=0$.
\end{lemma}

\begin{proof}
Restriction of simplicial mapping complexes from the simplex to its
boundary is a Kan fibration. Its image on vertices therefore consists
of whole components, precisely the freely nullhomotopic maps.
The components of the target are the orbits of $\pi_1 W$ on $\pi_d W$
under change of basepoint. The orbit of zero is a singleton.
\end{proof}

\begin{cor}\label{cor:modelamalg}
For $n\ge1$, the group $\pi_n B_T$ vanishes if and only if every
locally independent diagram of models on the nonempty proper subsets
of an $(n+2)$-element set admits an independent realization.
It suffices to test models of size at most $|L(T)|+\aleph_0$.
\end{cor}

\begin{proof}
For small models such a diagram, transported to the skeleton, is
exactly a map $\partial\Delta^{n+1}\to X^+$. A realization yields
a filler by taking a small elementary model containing the images,
and a filler supplies a realization in its top. By
Proposition~\ref{prop:compare} for a singleton, $|X^+|\simeq B_T$,
which is connected by joint embedding. Apply Lemma~\ref{lem:fill}.
The same comparison works with any larger infinite cardinal in place
of $\kappa$, so it applies to every given finite diagram of models.
\end{proof}

Here the empty face carries no model. In
Section~\ref{sec:homology} we will instead prescribe algebraically
closed faces, including a base at the empty face.

\section{Boundary types and profinite groups}\label{sec:stone}

Fix $n\ge1$. Choose a vertex $M$ of $X^+$ and denote its totally
degenerate $j$-simplex by $e_j$. A based $n$-simplex is an $x$ with
every face equal to $e_{n-1}$. Thus $x$ and $e_n$ have identical
abstract boundaries. What varies is the joint type of the embeddings
of the boundary into the top. We first show that this variation
measures exactly the homotopy class of $x$.

\subsection{One facet over the remaining faces}

\begin{lemma}\label{lem:types}
Two based $n$-simplices $x,y$ represent the same class in
$\pi_n(X^+,M)$ precisely when their labelled boundaries have the
same joint type in their respective tops.
\end{lemma}

\begin{proof}
In the Kan description of homotopy groups \cite{May}, every class
has a based representative, and equality is witnessed by an
$(n+1)$-simplex $z$ with
\[
 d_nz=x,\qquad d_{n+1}z=y,\qquad d_jz=e_n\quad (0\le j<n).
\]
Delete $d_{n+1}z$. The horn left over is the corresponding horn
of $s_nx$, whose deleted facet is $x$. Thus the horn prescribes
the joint type of the boundary of $x$ on the missing facet.
By Lemma~\ref{lem:horn} we can insert $y$ there exactly when it has
this boundary type.
\end{proof}

It will be useful to have the corresponding sphere in $B_T$.
Glue two abstract $n$-simplices along their entire boundary, with
opposite orientations and with vertex $0$ as basepoint. Use $x$
on the first and $e_n$ on the second. Taking top models on the face
poset, keeping the two tops distinct, gives a map of the subdivided
sphere into $B\cC$. This is the class of $x$ under
Proposition~\ref{prop:compare}. Indeed, on passing from $\ff X$ to
$|X^+|$, the second hemisphere and the common boundary collapse
to the basepoint. In $B\cC$ the arrows on this hemisphere need not
be identities.

Realize $e_n$ in $\frC$ via its top model. Select the facet opposite
vertex $0$ and set
\[
 \begin{aligned}
 F&=[n]\setminus\{0\}, & Q&=M_F,\\
 U&=\bigcup_{\oo\ne t\subsetneq F}M_t, &
 R&=\bigcup_{\substack{\oo\ne t\subsetneq[n]\\t\ne F}}M_t .
 \end{aligned}
\]
Here $U$ is the proper-face union of $Q$ and $R$ is the union of
the horn left on deleting $Q$. We have $U\subseteq Q\cap R$ and
$Q\ind_U R$ by putting $Q$ last in the boundary. For $n=1$ we have
$U=\oo$. Write $\bar Q$ for the labelled enumeration of $Q$ and
$\bar z$ for variables of the same sorts and length. Define
\begin{equation}\label{eq:stone}
 P_n=\{q\in S_{\bar z}(R):q|_U=\tp(\bar Q/U),\
                        q\text{ does not fork over }U\}.
\end{equation}

\begin{prop}\label{prop:stone}
Reading the type of the facet $Q$ in the coordinates of the horn
gives a bijection $\pi_n(B_T,M)\to P_n$. With the Stone topology
$P_n$ is compact Hausdorff and has a clopen base of size at most
$\kappa$.
\end{prop}

\begin{proof}
The labels identify the horn of any based simplex with that of $e_n$
by a partial elementary map, by Lemma~\ref{lem:horn}. This fixes the
coordinates of every parameter in $R$, in particular the images of
the proper faces of $Q$. The remaining facet has a type in
\eqref{eq:stone}. Conversely, a realization of any $q$ in that set
embeds $Q$ over its prescribed proper faces, independently of $R$
over $U$. Add a small elementary top. The resulting simplex is based,
and equality of the types $q$ is precisely equality of the full
boundary types. Now use Lemma~\ref{lem:types}.

The restriction condition is closed. Nonforking here excludes each
formula over $R$ that forks over the fixed set $U$, hence is closed
as well. There are at most $\kappa$ formulas in finite subtuples of
$\bar z$ with parameters in $R$.
\end{proof}

Transport the group law to $P_n$ by this bijection. To see why the
Stone topology is intrinsic, we ask what happens to a family of
based spheres at an ultrafilter.

\subsection{Ultrafilter limits of spheres}\label{sec:ed}

For a discrete set $D$, let $j:D\to\beta D$ be the Stone--\v Cech
compactification. Write $\overline E$ for the clopen closure of
$E\subseteq D$. The following observation applies to any complete
theory. It is the sheaf description of ultraproducts in our setting
\cite[Proposition~1.6 and Corollary~1.11]{Haine}.

\begin{lemma}\label{lem:beta}
Restriction to the principal points induces an equivalence
\[
                 \cB_T(\beta D)\simeq B(\cC^D).
\]
A homotopy inverse is induced by a functor whose stalk at each
$\mu\in\beta D$ is the ultraproduct at $\mu$.
\end{lemma}

\begin{proof}
For a family $(N_d)$ apply $j_*$ to the sorts and named relations.
Sections of a sort over $\overline E$ are the product over $d\in E$
of the corresponding sorts of $N_d$. The stalk at $\mu$ is the
colimit over $E\in\mu$ of these products and likewise for the
relations. Thus \L o\'s's theorem identifies the stalk with the
Morleyization of the ultraproduct. This verifies the sheaf model
axioms on stalks and gives the asserted functor on elementary maps.

The counit $j^*j_*\to\id$ is an isomorphism. For a sheaf model $N$,
the unit $N\to j_*j^*N$ is elementary on stalks. Indeed, for a tuple
of sections over a clopen the truth set of any formula is clopen,
since the complement is also named. It is therefore determined by
its intersection with $D$, which gives exactly the ultraproduct
truth test at $\mu$. The unit and counit give the required homotopies.
For the constant model $M$ the unit at $\mu$ is the diagonal map
$M\to M^D/\mu$.
\end{proof}

\begin{lemma}\label{lem:limit}
For stable $T$, restriction to $D$ identifies
$\pi_n(\cB_T(\beta D),M_{\beta D})$ with $P_n^D$. In these coordinates
restriction to $\mu\in\beta D$ sends a family $(q_d)$ to
$\lim_\mu q_d$ in the Stone topology.
\end{lemma}

\begin{proof}
The first assertion follows from Lemma~\ref{lem:beta} and
Propositions~\ref{prop:compare} and~\ref{prop:stone}.
Choose based representatives $x_d$ for the $q_d$. The spheres
formed from $x_d$ and $e_n$ all use the same finite face poset.
Their tuple gives a sphere in $B(\cC^D)$ representing the family,
as one checks by projection. Apply $j_*$ and take the stalk at
$\mu$. This takes the ultraproduct of the diagram at each face.
The new basepoint is $M^D/\mu$, and the unit gives a path to it
from $M$.

The proper faces are ultrapowers of fixed labelled models. Replace
each by its original model via the diagonal embedding, keeping the
two ultraproduct tops and composing the maps into them with the
diagonals. The diagonal maps and the identities at the tops give
a natural transformation to the ultraproduct diagram. Its homotopy
traces exactly the unit path at vertex $0$. Thus the change of
basepoint here is the one required by restriction, also in degree one.

In the first top, the truth of a formula in finitely many boundary
labels is now its truth on a set of indices belonging to $\mu$.
The horn has its fixed joint type, and every parameter from $R$
occurs among its labels. Hence the type of the remaining facet over
$R$ is $\lim_\mu q_d$ by \L o\'s's theorem. This type belongs to
$P_n$ by closedness. The other hemisphere has the boundary type of
$e_n$. We have thus verified independence for the diagonal boundaries
without needing any assertion about nonforking over varying bases
in ultraproducts.

Shrink each top to a small elementary model containing its diagonal
boundary. The inclusions give a second homotopy, fixed on the boundary.
After transport to the skeleton both halves are based simplices.
The second represents the identity by Lemma~\ref{lem:types}, so the
sphere represents exactly the asserted limit.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:A}]
Every function $D\to P_n$ extends uniquely to a continuous function
$\beta D\to P_n$. Lemma~\ref{lem:limit} says that restriction to
points realizes this extension. Thus evaluation gives a bijection
onto $\cts(\beta D,P_n)$.

For an ED space $S$ let $D$ be its underlying discrete set. The
canonical surjection $p:\beta D\to S$ has a continuous section $a$
by projectivity \cite{Gleason}. Evaluation on $S$ is injective since
$a^*p^*=\id$, and its values are continuous since $p$ is a quotient
map. To realize a continuous function $S\to P_n$, realize its pullback
to $\beta D$ and restrict along $a$. Evaluation is natural and
preserves the group operations pointwise.

This also proves continuity of the group law. Take $D$ to be the
underlying set of $P_n\times P_n$. Both components of the canonical
surjection $\beta D\to P_n\times P_n$ are represented by classes.
Their product represents a continuous map, which is multiplication
composed with that surjection. The quotient property proves continuity
of multiplication, and the same argument gives continuity of inversion.

A compact Hausdorff group with a clopen base is profinite. Indeed,
the stabilizer under left translation of a clopen identity
neighbourhood $W$ lies in $W$ and is open by compactness of $W$ and
its complement. It has finite index, so its normal core is open.
These cores give a neighbourhood base, and compactness identifies
the group with the inverse limit of the corresponding finite quotients.
The weight bound is that of Proposition~\ref{prop:stone}.

Every base model is joined to a small one by an elementary inclusion.
Pulling back that path to all tests gives natural changes of basepoint.
Finally, an isomorphism between two represented functors on ED spaces
induces a bijection on points. The same quotient maps from Stone--\v Cech
spaces test continuity of this bijection and its inverse. Hence the
topological group is determined up to isomorphism.
\end{proof}

\subsection{Multiplication by changing a common facet}\label{sec:quot}

The set of types in \eqref{eq:stone} has a second description.
To extend a type over $U$ without forking, it suffices to choose
its extension to $\acl(U)$. Some choices become indistinguishable
on restriction to $R$. Put
\[
 D_0=\acl(U),\qquad H=\Aut(D_0/U),\qquad
 K=\res_{D_0}\Aut(\frC/R),\qquad B_0=D_0\cap\dcl(R).
\]
Here $\res$ denotes the image under restriction, and automorphisms
of subsets are elementary permutations in imaginaries. Give $H$
and $\Aut(B_0/U)$ the topology of pointwise convergence on finite tuples. This is a
profinite group, since elementary permutations form a closed subgroup
of the product of the permutation groups of the finite orbits.

\begin{theorem}\label{th:group}
The subgroup $K$ is closed and normal in $H$, and $H$ preserves $B_0$.
There are isomorphisms of profinite groups
\begin{equation}\label{eq:quot}
                P_n\cong H/K\cong\Aut(B_0/U).
\end{equation}
In particular $\Aut(B_0/U)$ is abelian for $n\ge2$. For the boundary
of $e_n$ we have
\[
       \pi_n B_T=0 \quad\Longleftrightarrow\quad
       \acl(U)\cap\dcl(R)=\dcl(U).
\]
\end{theorem}

\begin{proof}
Since $Q$ is an elementary model containing $U$, every element of
$D_0$ is definable from $\bar Q$ in imaginaries. For $g\in H$,
transport $\tp(\bar Q/D_0)$ by applying $g$ to its parameters, take
its unique nonforking extension to $D_0 R$, and restrict to $R$.
Call the result $q_g$. Algebraic enlargement of the base does not
fork, so $q_g\in P_n$. In particular $q_1$ is the class of $e_n$.

Every $q\in P_n$ arises this way. Carry $\bar Q$ to a realization
of $q$ by an automorphism over $U$ and restrict it to $D_0$.
Nonforking over $U$ persists on adjoining $D_0$ to $R$, so
stationarity gives the prescribed extension. Moreover,
\begin{equation}\label{eq:coset}
                  q_g=q_h \quad\Longleftrightarrow\quad hg^{-1}\in K .
\end{equation}
Indeed, choose the realizing tuples with the indicated types over
$D_0 R$. An automorphism over $R$ taking the first tuple to the second
must take $g(d)$ to $h(d)$ for each $d\in D_0$, by definability
from the enumeration. Conversely an automorphism over $R$ acting
this way carries the first type over $D_0 R$ to the second by
stationarity.

The map $g\mapsto q_g$ is continuous. Testing any one formula of
the transported type over $D_0$ involves only finitely many algebraic
parameters. Thus in $H\times S_{\bar z}(D_0 R)$ the condition of
having that restriction is closed, as is nonforking over $D_0$.
The image of this compact locus in $H\times P_n$ is the graph of
the map, proving continuity.

At this point \eqref{eq:coset} identifies a coset space. To find the
multiplication, write $a_g$ for the class of $q_g$ and compose paths
in order of traversal. In $H$ we write $g\sigma=g\circ\sigma$.
Gluing representatives of $a_g$ and $a_h$ along their common boundary
gives the class $a_ga_h^{-1}$. Indeed, on the $|X^+|$ side of
Proposition~\ref{prop:compare}, the two hemispheres have opposite
orientations and the common boundary collapses to the basepoint.

Fix $\sigma\in H$ and extend it to an automorphism over $U$.
Take a small model $Q'$ containing $Q$ and its image. The inclusion
and the chosen automorphism give two embeddings
\[
                       j_1,j_\sigma:Q\longrightarrow Q'
\]
fixing $U$ and acting on $D_0$ as $1,\sigma$, respectively.
Replace the common facet by $Q'$, keeping all its proper faces in
$U$. For each $b=g,h$ embed $Q'$ over $U$ with action $b$ on
$D_0$, independently of $R$ over $D_0$. This is the same stationary
extension construction as for $Q$. Add a small top containing this
image and $R$ in each hemisphere. We now have one sphere diagram
with enlarged common facet. It is a diagram in $\cC$.
We only need its two restrictions to represent based simplices of
$X^+$.

Restrict that facet in both hemispheres along $j_1$. The two types
are $q_g,q_h$. Restriction along $j_\sigma$ gives $q_{g\sigma}$
and $q_{h\sigma}$. Both restricted diagrams map to the enlarged
diagram by natural transformations, using the chosen embedding
at the common facet and identities elsewhere. They fix vertex $0$
because it lies outside $F$. The resulting based homotopies give
\[
                   a_{g\sigma}a_{h\sigma}^{-1}=a_ga_h^{-1}.
\]
Taking $h=1$ gives $a_{g\sigma}=a_ga_\sigma$. With the opposite
convention for path multiplication one composes the degree-one
identification with inversion. Equation~\eqref{eq:coset} now identifies
$K$ as the kernel of a continuous surjective homomorphism. Compactness
gives the first topological isomorphism.

Finally $B_0=D_0^K$, so normality makes $B_0$ invariant under $H$.
If $g\notin K$, closedness supplies a finite tuple $d$ in $D_0$
with $g(d)\notin Kd$. The finite set $Kd$ has an imaginary code
algebraic over $U$ and fixed over $R$. Its code belongs to $B_0$
and is moved by $g$. Thus the kernel of restriction to $B_0$ is
exactly $K$. Every elementary permutation of $B_0$ over $U$ extends
by homogeneity, and compactness again gives the topological
isomorphism. The fixed points of $H$ in $D_0$ are precisely
$\dcl(U)$, giving the vanishing criterion.
\end{proof}

In degree one $Q$ and $R$ are vertex models and $U=\oo$, so we
recover $\Aut(\acl(\oo)/\oo)$. In degree two the proper faces of
$Q$ are the two end vertices of an edge. We can now read the
obstruction of the opening triangle directly from the other two edges.

\begin{example}[The two arrows]\label{ex:check}
Take $A=\Z/2$ in Proposition~\ref{prop:band}. Denote the vertex models
of $e_2$ by $V_0,V_1,V_2$. Their object sets are disjoint by
independence, since no object is algebraic over $\oo$. Take the
missing edge to be $\{1,2\}$, so $U=V_1\cup V_2$. Choose objects
$a\in V_1$, $b\in V_2$ and an arrow $\alpha:a\to b$. Then
\[
                      \acl(U)=\dcl(U,\alpha).
\]
Indeed $\alpha$ is algebraic over $U$, and composition and inversion
generate from $U,\alpha$ the full subgroupoid on the union of the
two object sets. This subgroupoid is an elementary model, hence
its imaginary expansion is algebraically closed. The twist taking
value zero on the objects of $V_1$ and one on those of $V_2$ fixes
$U$ and exchanges the two arrows. Thus $H$ has order two.

Both arrows factor through any chosen object of $V_0$ by arrows
in the two remaining edge models. Hence $\alpha\in\dcl(R)$ and
$B_0=D_0$. The two ways to identify the missing edge give exactly
the two elements of $\pi_2 B_T$.
\end{example}

\section{Compact limits and the derived Stone embedding}\label{sec:limits}

Suppose we are given a pointed connected condensed space $Y$ and know
that each $\pi_nY$ is profinite. We can immediately write each group
as an inverse limit of finite groups. To do the same for $Y$ we must
account for the action of $\pi_1Y$ and for the maps attaching successive
Postnikov stages. The derived Stone embedding allows us to keep these
maps. We begin with a limit calculation that will also be needed when
we pass from spaces to groups.

\subsection{Strict limits of compact Kan complexes}

Call a simplicial compact Hausdorff space $K$ a \emph{compact Kan
complex} if its underlying simplicial set $UK$ is Kan. We always use
degreewise continuous maps. Put
\[
             \mathcal R(K)(S)=\big|\cts(S,K_\bullet)\big|
\]
for $S$ extremally disconnected. This defines a condensed space.
Indeed, the simplicial set of continuous maps takes disjoint unions
to products, and realization preserves finite products. Moreover,
$\cts(S,K_\bullet)$ is Kan. The map from the space of simplices to
the space of horns of any fixed shape is a continuous surjection of
compact Hausdorff spaces, so a family of horns over $S$ lifts by
projectivity.

The case $S=\beta D$ also gives arbitrary powers. In each degree every
function on the discrete set $D$ has a unique continuous extension.
Since the ordinary product of Kan complexes computes their product
in spaces, we get
\begin{equation}\label{eq:betaK}
             \mathcal R(K)(\beta D)\simeq |UK|^D .
\end{equation}
In particular, a weak equivalence on underlying simplicial sets induces
an equivalence on all ED tests, by retraction.

\begin{lemma}[Compact limit comparison]\label{lem:compact}
Let $(K_i)_{i\in I}$ be a strict diagram of compact Kan complexes
indexed by a small nonempty cofiltered ordinary category. The degreewise
limit $K=\lim_i K_i$ is a compact Kan complex, and the natural maps
\[
       UK\longrightarrow\holim_i UK_i,\qquad
       \mathcal R(K)\longrightarrow\lim_i\mathcal R(K_i)
\]
are equivalences in spaces and in $\Cond$, respectively.
\end{lemma}

\begin{proof}
For a horn in $UK$, its fillers at each stage form a nonempty compact
Hausdorff space. Their inverse limit is nonempty. In fact, the
compatibility equations are closed in the product, and a cone over
any finite collection of objects and arrows supplies a simultaneous
solution to the corresponding equations. This proves the Kan condition.

The same argument applies twice to a homotopy class, first to choose
representatives and then to compare them. More precisely,
\begin{equation}\label{eq:compactpi}
  \pi_0(UK)\cong\lim_i\pi_0(UK_i),\qquad
  \pi_r(UK,x)\cong\lim_i\pi_r(UK_i,x_i) \quad(r\ge1)
\end{equation}
for $x=(x_i)$ a vertex in the second formula. In degree zero the set of
vertices in a given component is compact, since it is the image of the
edges starting at any one of them. In positive degree use $r$-simplices
with boundary constant at $x_i$. The representatives of a fixed class
again form a compact set. Fix one representative and project the
space of elementary homotopies from it to its other endpoint.
The prescribed faces of the $(r+1)$-simplices defining these homotopies
impose closed conditions, and in a Kan complex one such homotopy
suffices \cite{May}. A compatible family of classes admits a compatible family
of representatives by compactness. For two such families, apply
compactness to the spaces of edges or elementary homotopies between
them. This proves both assertions in \eqref{eq:compactpi}.

It follows that the strict limit preserves objectwise weak equivalences
between these diagrams. We use this fact to compare strict cones with
coherent cones. In the Bousfield--Kan model \cite[Chapter~XI]{BK} put
\[
             K'_i=\holim_{(i\to j)\in i/I} UK_j ,
\]
where $i/I$ is the category of arrows out of $i$. This is a Kan
complex. Give its $p$-simplices the topology obtained by viewing a
coherent cone as a family of maps
\[
     \Delta^p\times\Delta^s\longrightarrow UK_{j_s}
     \qquad (i\to j_0\to\cdots\to j_s).
\]
Each mapping set is compact Hausdorff in its simplex coordinates,
and the coherence equations cut out a closed subspace of the product.
Restriction along an arrow $i\to i'$ gives a continuous simplicial
map $K'_i\to K'_{i'}$. The strict cones give a map of diagrams
$K_i\to K'_i$, a weak equivalence at $i$ because $\id_i$ is initial
in $i/I$.

In a compatible family of these cones the datum on
$i\to j_0\to\cdots\to j_s$ is determined by the datum starting with
$\id_{j_0}$. The equations on the latter data are exactly the coherent
cone equations on $I$. Thus $\lim_i K'_i\cong\holim_i UK_i$ as
simplicial sets. Applying \eqref{eq:compactpi} to the map of diagrams
proves the first comparison, without any fibration assumption on
the transition maps. At $\beta D$ the second comparison is the
$D$-th power of the first by \eqref{eq:betaK}, since powers commute
with limits in spaces. Every ED test is a retract of such a $\beta D$.
\end{proof}

\Needspace{12\baselineskip}
\begin{prop}\label{prop:BG}
For a simplicial profinite group $G$ there are natural isomorphisms
\[
              \pi_{r+1}\BG{G}\cong\ul{\pi_r(UG)} \qquad(r\ge0),
\]
where the group on the right has the profinite Moore quotient topology.
If the weights of the $G_m$ are bounded by an infinite cardinal
$\kappa$, so are the weights of these groups. For every small
cofiltered ordinary diagram of simplicial profinite groups the canonical
map
\begin{equation}\label{eq:strictBG}
                 \BG{\bigl(\lim_i G_i\bigr)}
                  \longrightarrow\lim_i\BG{G_i}
\end{equation}
is an equivalence, with the limit on the left taken degreewise.
\end{prop}

\begin{proof}
The reduced classifying complex $\bar W G$ has one vertex and
$(\bar W G)_m=G_{m-1}\times\cdots\times G_0$ for $m>0$.
It is a compact Kan complex. Applying $\cts(S,-)$ gives the
corresponding construction for the simplicial group $\cts(S,G_\bullet)$.
The comparison with the bar construction and the universal bundle
therefore give natural equivalences
\[
        \mathcal R(\bar W G)\simeq\BG{G},\qquad
        \Omega\BG{G}\simeq\mathcal R(G)
\]
\cite[Chapter~V, \S\S3--6]{GJ}. Since $\bar W$ commutes with strict
limits, Lemma~\ref{lem:compact} gives \eqref{eq:strictBG}.

For clarity, take Moore chains $N_rG=\bigcap_{i=0}^{r-1}\ker d_i$
with differential $d_r$ for $r>0$. The cycle group $Z_rG$ is closed, with
$Z_0G=G_0$, and $d_{r+1}N_{r+1}G$ is a compact normal subgroup of $Z_rG$.
The quotient is profinite. The functor $\cts(S,-)$ preserves the
cycle equations, and projectivity lifts continuous families through
both surjections
\[
       N_{r+1}G\twoheadrightarrow d_{r+1}N_{r+1}G,\qquad
       Z_rG\twoheadrightarrow\pi_r(UG).
\]
Thus computing the Moore quotient after taking continuous maps gives
precisely the continuous maps into the quotient. This also covers the
component group in degree zero. Finally, closed subspaces and compact
Hausdorff quotients preserve the weight bound. For a quotient map $q$,
the opens complementary to $q(X\setminus U)$, where $U$ ranges over
finite unions of basic opens of the source $X$, form a basis by
compactness of the fibres.
\end{proof}

\subsection{From homotopy groups to a pro-space}\label{sec:stoneembedding}

Write $\An_\pi$ for the $\infty$-category of $\pi$-finite spaces.
Barwick and Haine's derived Stone embedding
\cite[Example~3.3.10]{BH} is the fully faithful functor
\[
      \iota:\Pro(\An_\pi)\hookrightarrow\Cond,\qquad
      (X_i)_i\longmapsto\lim_i\Delta X_i .
\]
Its limit property can be read off on ED tests. Regard $S$ as the
pro-object of its finite clopen quotients $Q$. For any space $Z$,
$(\Delta Z)(S)\simeq\colim_Q Z^Q$, with maps given by refinement.
For sets this is the description by locally constant functions.
Realizing a simplicial set gives the general formula, since each $Q$
is finite. The mapping formula for pro-objects gives
\[
        (\iota X)(S)\simeq\lim_i\colim_Q X_i^Q
                 \simeq\Map_{\Pro(\An_\pi)}(S,X).
\]
It follows that $\iota$ preserves small limits. Full faithfulness
then puts the pullback of \emph{any} two arrows between objects of
the image with a common target back in the image. This is what will
allow us to use the actual Postnikov invariants of $Y$.

\Needspace{6\baselineskip}
\begin{prop}[Connected derived Stone criterion]\label{prop:derived}
Let $Y$ be a pointed connected object of $\Cond$. If each $\pi_mY$
for $m\ge1$ is represented by a profinite group, then $Y$ lies in
the image of $\iota$. It admits a presentation by pointed connected
$\pi$-finite spaces.
\end{prop}

\begin{proof}
The essential image assertion is due to Kaminski
\cite[Theorems~4.9 and~4.10]{Kaminski}. We recall the argument,
keeping track of the monodromy. Let $P$ represent $\pi_1Y$ and write
$B=B\ul P$. By Proposition~\ref{prop:BG} applied to constant simplicial
groups, $\tau_{\le1}Y\simeq B\simeq\lim_J\Delta B(P/J)$, where $J$
ranges over the open normal subgroups of $P$. Similarly, for a
profinite abelian group $A$,
\begin{equation}\label{eq:EMlimit}
           K(\ul A,m)\simeq\lim_V\Delta K(A/V,m) \qquad(m\ge1),
\end{equation}
with $V$ open in $A$. Indeed, the Dold--Kan construction on $A$ in
degree $m$ uses only finite powers of $A$ in each simplicial degree.
Apply Lemma~\ref{lem:compact} and observe that for a finite quotient
the resulting object is constant, since $\Delta$ preserves realization.

Now give $A$ a $P$-action in condensed groups. It is continuous, by
full faithfulness on profinite sets. For any open subgroup of $A$ its
stabilizer is open in $P$, by continuity and compactness of the
subgroup. Intersecting its finitely many translates shows that
the invariant open subgroups are cofinal. For each such $V$ the
action on $M=A/V$ factors through some finite $F=P/J$. The associated
bundle is the pullback
\begin{equation}\label{eq:twist}
     K(\ul M,m)\mathbin{/\mkern-6mu/}\ul P
       \simeq B\times_{\Delta BF}
                    \Delta\bigl(K(M,m)\mathbin{/\mkern-6mu/}F\bigr),
\end{equation}
where the double slash denotes the homotopy quotient. The total
space over $BF$ is $\pi$-finite by the fibre sequence. Thus the
left side belongs to the image of $\iota$.

The quotient maps of $P$-modules give a diagram of these bundles
over $B$, independently of the choices of $F$. Its limit in the
slice is the bundle for $A$. Indeed, pullback along the effective
epimorphism $*\to B$ detects equivalences and preserves limits of
objects over $B$, reducing the assertion to \eqref{eq:EMlimit}.
The indexing category is weakly contractible, so this limit in
the slice also computes the limit of the total spaces. Consequently
the bundle for $A$ lies in the image, even if the action on $A$
has infinite image.

For $n\ge2$ take $\ul A=\pi_nY$ and let $E\to B$ be the resulting
bundle with fibre $K(\ul A,n+1)$. The coefficient system on
$\tau_{\le n-1}Y$ comes from the $P$-action just considered. In fact
descent along the basepoint gives an action of the loop space on
$\ul A$, and this action factors through the group of components
because the automorphism object of $\ul A$ is $0$-truncated. The
object $Y\to B$ is $1$-connected in the slice over $B$, as its
fibre at the basepoint is $1$-connected. In degrees at least one
its relative truncations are the absolute truncations with their
maps to $B$, since $B$ is $1$-truncated. The map $\tau_{\le n}Y\to\tau_{\le n-1}Y$ is an $n$-gerbe
whose band is the pullback of the local system $\ul A_B$ on $B$
associated to the $P$-action. Indeed, this identification of
the band can be checked after pullback along $*\to B$, where
the coefficient group is $\ul A$, with descent given by that action.
In the slice $\Cond_{/B}$, gerbes
with this band are classified by maps to $K_B(\ul A_B,n+1)=E$
\cite[Theorem~7.2.2.26]{HTT}. Thus the Postnikov formula
\cite[Lemma~2.15]{Kaminski} takes the following form without a
choice of section of $Y\to B$.
\begin{equation}\label{eq:post}
            \tau_{\le n}Y\simeq \tau_{\le n-1}Y\times_E B .
\end{equation}
The maps into $E$ are the twisted $k$-invariant and the zero section.
Induction places all truncations in the image. The tower converges
on each ED test, hence in $\Cond$, proving the first assertion.

\Needspace{10\baselineskip}
In a presentation $Y\simeq\lim_i\Delta Y_i$, the basepoint specifies
a coherent family $y_i\in Y_i$ by evaluation at $*$. Replace $Y_i$
by the component of $y_i$, using the pointed pullback over $\pi_0Y_i$.
The new limit is
\[
                    Y\times_{\lim_i\Delta\pi_0Y_i}* .
\]
The indicated point in the base is a monomorphism, since the base is
$0$-truncated. The map from the connected $Y$ factors through this
point, so the projection of the pullback to $Y$ is an equivalence.
\end{proof}

\section{A simplicial profinite group of bounded weight}\label{sec:strict}

To construct a theory from $Y$, we need finite groups and actual
homomorphisms to describe the fibres of the covers and their face maps.
Proposition~\ref{prop:derived} supplies a diagram of spaces. A choice
of a group model for each space separately would still leave us the
problem of lifting every transition map compatibly with composition.
Instead we use the Kan loop group, which is functorial, and complete
it in each degree. We first determine the effect of this completion
on a single stage.

\subsection{Finite quotients of a free group}

Write $\widehat H=\lim_{N\triangleleft_f H}H/N$ for the profinite
completion of a discrete group $H$, where $N$ runs over normal
subgroups of finite index. We use the completed loop group as in
Quick \cite[\S\S3.3--3.7, Theorem~3.11 and Corollary~3.15]{Quick}.
For our comparison in $\Cond$ we give an argument by mapping into
$\pi$-finite spaces. There is no rank bound on the free groups
that occur in this argument.

\begin{lemma}\label{lem:free}
For a free group $F$ and a $\pi$-finite space $Z$, precomposition
with the quotient maps induces an equivalence
\begin{equation}\label{eq:free}
      \colim_{N\triangleleft_f F}\Map(B(F/N),Z)
                            \longrightarrow\Map(BF,Z).
\end{equation}
The colimit is taken in order of refinement of the quotients.
\end{lemma}

\begin{proof}
Let $M$ be a finite abelian $F$-module. Restricting to the cofinal
family of quotients through which the action factors, we claim that
\begin{equation}\label{eq:good}
              \colim_N H^s(F/N,M)\xrightarrow{\ \sim\ }H^s(F,M)
              \qquad(s\ge0).
\end{equation}
This is immediate for invariants. In degree one a crossed homomorphism
$c$ factors through a finite quotient, by taking the image of
$g\mapsto(c(g),\rho(g))$ in $M\rtimes\rho(F)$, where $\rho$ is the
action. Two such cocycles differing by a coboundary on $F$ differ by
the same coboundary on a common refinement, since the quotient map
is surjective.

In higher degrees the right side vanishes because $BF$ has a graph
model. To kill a class $\alpha\in H^s(H,M)$ with $H$ a finite quotient
of $F$ and $s\ge2$, first reduce to an extension of finite groups.
Embed $M$ into the finite coinduced module of functions $H\to M$.
Since this module has zero positive cohomology, the connecting map
from the cohomology of the cokernel in degree $s-1$ is surjective.
Iterating until degree two expresses $\alpha$ as a succession of
connecting images of a class in $H^2(H,M')$ for a finite $H$-module
$M'$. Represent this last class by
\[
                     1\to M'\to E\to H\to1 .
\]
The pullback to $E$ splits by the diagonal. Naturality of all the
connecting maps shows that $\alpha$ also dies on $E$. Lift $F\to H$
to $E$ on a free basis. The image of the lift is a finite quotient
of $F$ refining $H$ on which $\alpha$ vanishes. This proves
\eqref{eq:good}.

It suffices to prove \eqref{eq:free} for connected $Z$, since the
domains are connected. The assertion for sets is immediate. For
$Z=B\Lambda$ with $\Lambda$ finite, the mapping spaces are the nerves
of the conjugation groupoids of homomorphisms into $\Lambda$. Every
homomorphism factors through a finite quotient, and conjugacies,
including automorphisms, are detected on common refinements.

Proceed up the Postnikov tower of $Z$. At a step with fibre $K(M,s)$,
$s\ge2$, compare the spaces of lifts of a map into the previous stage.
By induction we may take this map to be defined over some $B(F/N)$,
up to a path. Filtered colimits commute with finite limits in spaces,
so the fibre on the left is the colimit of the lift spaces over
refinements of this quotient. By the Postnikov pullback
\eqref{eq:post} in ordinary spaces, the obstruction is the pulled-back
$k$-invariant in degree $s+1$ with the induced local coefficients.
By \eqref{eq:good} it vanishes on $BF$ exactly when it vanishes on
some refinement. Choose a lift there if it exists. Using this lift
as origin identifies the lift space with the space of sections of
the associated $K(M,s)$-bundle. In degrees $0\le j\le s$ the homotopy
groups of this section space are $H^{s-j}(-,M)$, by looping the
coefficient bundle $j$ times, and the higher groups vanish. Before
choosing a lift, the set of components, when nonempty, is a torsor
under $H^s(-,M)$.
Now \eqref{eq:good} identifies the components and all the based
homotopy groups, since they commute with filtered colimits. This
proves the comparison on fibres and completes the induction.
\end{proof}

\subsection{Completion of the loop group}

\begin{lemma}[Comparison at a finite stage]\label{lem:stage}
Let $K$ be a reduced simplicial set whose realization is $\pi$-finite.
Write $LK$ for its Kan loop group and $\widehat{LK}$ for its
degreewise profinite completion. There is a natural pointed equivalence
\begin{equation}\label{eq:stage}
                   \Delta |K|\ \xrightarrow{\ \sim\ }\ \BG{\widehat{LK}} .
\end{equation}
\end{lemma}

\begin{proof}
For a free group $F$ consider $\Delta BF\to B\ul{\widehat F}$.
By Proposition~\ref{prop:BG} the target is $\lim_N\Delta B(F/N)$.
Hence, for every $\pi$-finite $Z$, the map induced by precomposition
identifies with
\[
 \begin{array}{ccc}
 \Map_{\Cond}(B\ul{\widehat F},\Delta Z)&\longrightarrow&
                   \Map_{\Cond}(\Delta BF,\Delta Z)\\
 \big\downarrow\rlap{\,$\scriptstyle\simeq$}&&
                   \big\downarrow\rlap{\,$\scriptstyle\simeq$}\\
 \displaystyle\colim_N\Map(B(F/N),Z)&\longrightarrow&\Map(BF,Z).
 \end{array}
\]
The left vertical equivalence uses full faithfulness of $\iota$ and
the pro-mapping formula. The right one uses $\Delta\dashv(-)(*)$
and $(\Delta Z)(*)\simeq Z$. Lemma~\ref{lem:free} identifies the
bottom arrow as an equivalence.

Apply this calculation to each free group $(LK)_q$. Realizing the
comparison maps in $q$ and using the pointed unit $K\to\bar W LK$
of the loop group adjunction \cite[Chapter~V, Proposition~6.3]{GJ}
gives
\[
             \Delta |K|\simeq\Delta B(LK)
                     \longrightarrow\BG{\widehat{LK}} .
\]
Indeed, realization commutes with finite products, and the two
realizations in the bar construction commute. Mapping out of a
realization gives a limit. The displayed map therefore induces
equivalences on maps into all $\Delta Z$ as above.

The source belongs to the image of $\iota$ by the hypothesis on $K$.
The target is connected with profinite homotopy groups by
Proposition~\ref{prop:BG}, so Proposition~\ref{prop:derived} places
it in the same image. Every object of that image is a limit of
constant $\pi$-finite targets. Thus the comparison induces an
equivalence on maps into every object of the image and is itself
an equivalence by Yoneda. The map used throughout is functorial in
$K$. The choice of a free basis in Lemma~\ref{lem:free} entered only
the proof of vanishing.
\end{proof}

\begin{theorem}[Strict presentation]\label{th:strict}
Every pointed connected condensed space $Y$ with profinite homotopy
groups admits a pointed equivalence $Y\simeq\BG{G}$ for a simplicial
profinite group $G$. The same holds for the limit of any small
cofiltered diagram of constant pointed connected $\pi$-finite spaces.
\end{theorem}

\begin{proof}
By Proposition~\ref{prop:derived} it suffices to treat the second
case. Write the diagram as $(\Delta Y_i)$ and reindex by the
opposite $I$ of a directed poset using the dual of
\cite[Proposition~5.3.1.18 of the
\href{https://www.math.ias.edu/~lurie/papers/HTT.pdf}{online edition}]{HTT}. Present $(Y_i)$ by a strict
$I$-diagram of pointed Kan complexes. This is diagram rectification
\cite[Proposition~4.2.4.4]{HTT} for the combinatorial simplicial
model category of pointed simplicial sets, applied to the counit
from the simplicial rigidification of the nerve of $I$ to $I$.
A projectively fibrant and cofibrant representative models the given
diagram with its coherences.

In each complex take the full simplicial subset $K_i$ on the base
vertex. This construction is functorial for pointed maps. It gives
a Kan complex because horns in dimensions at least two contain all
vertices, and a one-dimensional horn has a constant filler. The
inclusion is a weak equivalence. Both complexes are connected, and
the based simplices computing positive homotopy groups and the
homotopies between them already lie in $K_i$.

Define $G$ by the ordinary degreewise inverse limit
\begin{equation}\label{eq:construction}
                  G_\bullet=\lim_{i\in I}\widehat{(LK_i)_\bullet}.
\end{equation}
By naturality in Lemma~\ref{lem:stage} and the limit comparison
\eqref{eq:strictBG} we have pointed equivalences
\[
       Y\simeq\lim_i\Delta |K_i|
          \xrightarrow{\ \sim\ }\lim_i\BG{\widehat{LK_i}}
          \xleftarrow{\ \sim\ }\BG{G}.
\]
In particular, the limit in the second assertion is connected.
\end{proof}

\begin{remark}
It matters that we complete the loop groups of the stages of a
presentation of $Y$. For instance, take $P=\prod_{m\ge1}\Z/2$ and
$Y=B\ul P$. Taking the ultralimit along a nonprincipal ultrafilter on
the indices defines a homomorphism $P_{\rm disc}\to\Z/2$. It vanishes
on the dense subgroup of elements of finite support and takes the
constant sequence of ones to $1$. Thus it is discontinuous for the
given topology on $P$. It extends continuously to $\widehat{P_{\rm disc}}$,
so the continuous surjection $\widehat{P_{\rm disc}}\to P$ cannot be
injective. The ordinary space $Y(*)$ alone does not specify which
finite quotients to use.
\end{remark}

\subsection{Bounding the weight of a strict presentation}\label{sec:weight}

A free group on countably infinitely many generators already has uncountably
many subgroups of index two, one for each nonzero assignment of
values in $\Z/2$ to the generators. Thus we have no direct control
over the weights of the terms in \eqref{eq:construction}. We will keep enough finite
coordinates to distinguish the homotopy classes and enough maps
between them to exclude classes that disappear in the full limit.

\begin{lemma}\label{lem:thin}
Let $G$ be a simplicial profinite group and let $\kappa$ be infinite.
If $w(\pi_r(UG))\le\kappa$ for all $r\ge0$ in the Moore quotient
topology, there is a morphism $G\to G'$ of simplicial profinite groups
inducing an equivalence $\BG{G}\simeq\BG{G'}$, with
$w(G'_m)\le\kappa$ for every $m$.
\end{lemma}

\begin{proof}
First extend a single finite continuous quotient $u:G_k\to F$
to a system of finite quotients on the simplicial group. Put
\[
      N_m(u)=\bigcap_{\theta:[k]\to[m]}
              \ker\bigl(G_m\xrightarrow{\theta^*}G_k
                                  \xrightarrow{u} F\bigr).
\]
Composition of operators makes $N_\bullet(u)$ a simplicial normal
subgroup, open in every degree since there are only finitely many
$\theta$ for fixed $k,m$. The identity operator gives
$N_k(u)\subseteq\ker u$. Use the canonical quotients by open
normal subgroups and take all finite intersections of the resulting
systems as a directed poset $I$ ordered by refinement. For the
corresponding quotient groups $H_i$ we have $H_j\to H_i$ when
$j\ge i$. Each $H_i$ is finite in every degree. The map
$G\to\lim_{i\in I^{\op}} H_i$ is injective by separation and surjective by
compactness applied to the fibres over compatible coordinates.
Thus it is a degreewise homeomorphism.

Set $A^r=\pi_r(UG)$ and $A_i^r=\pi_r(UH_i)$. The latter are finite,
and \eqref{eq:compactpi} identifies $A^r$ with $\lim_{i\in I^{\op}} A_i^r$
topologically, by continuity and compactness. For each $r$ select
at most $\kappa$ indices whose projections separate points of $A^r$.
Indeed, for each member of a neighbourhood basis at the identity
there is a finite intersection of projection kernels contained in it.
A common refinement gives one kernel contained in that intersection.

For every $i$ and $r$ we can also choose $j(i,r)\ge i$ such that
\begin{equation}\label{eq:stabilize}
     \im(A_{j(i,r)}^r\to A_i^r)=\im(A^r\to A_i^r).
\end{equation}
The right hand side is the intersection of the images from all
refinements. For an element in this intersection the spaces of its
lifts at the refining stages are nonempty compact sets, so they admit
a compatible family. Since $A_i^r$ is finite, a common upper bound of
finitely many refinements already gives the intersection.

Start with the separating indices in all degrees and one arbitrary
index. At each step adjoin an upper bound for each finite subset
of the current set and the indices $j(i,r)$ for every current $i$
and every $r\ge0$. After countably many steps the union $J$ is
directed and $|J|\le\kappa$. We do not require $J$ to be cofinal
in $I$. The map
\[
                       A^r\longrightarrow\lim_{i\in J^{\op}} A_i^r
\]
is injective by separation. For surjectivity take a compatible tuple
on $J$. Each coordinate lifts to $A^r$ by \eqref{eq:stabilize}.
Any finitely many coordinates lift together, by lifting their
coordinate at a common upper bound in $J$. Compactness gives one lift
of the entire tuple.

Set $G'=\lim_{i\in J^{\op}} H_i$. Each term is a closed subspace of a product of
at most $\kappa$ finite sets. By \eqref{eq:compactpi} the map
$G\to G'$ induces topological isomorphisms on all Moore homotopy
groups. Proposition~\ref{prop:BG} now gives the equivalence of
classifying spaces, since on every ED test they are connected and
the map induces isomorphisms on all homotopy groups.
\end{proof}

\begin{prop}[Small systems of finite stages]\label{prop:tower}
Conditions \textup{(ii)}, \textup{(iii)} and \textup{(iv)} of
Theorem~\ref{th:class} are equivalent. When $\kappa=\aleph_0$ the
presentation in \textup{(iv)} can be taken to be an inverse sequence.
\end{prop}

\begin{proof}
Theorem~\ref{th:strict}, Proposition~\ref{prop:BG} and
Lemma~\ref{lem:thin} give (ii) $\Rightarrow$ (iii).
Here the topology on each Moore quotient agrees with that of the
corresponding representing group by full faithfulness on profinite
sets.

Given (iii), use the quotients $H_i$ in the proof of
Lemma~\ref{lem:thin}. It suffices to take one quotient by each open
normal subgroup in each degree. There are at most $\kappa$ choices
in all, since a clopen set is a finite union of basic opens. The
poset of finite intersections still has size at most $\kappa$.

To impose a truncation bound at each stage, take the diagram
\[
              (\cs_d H_i)_{(i,d)\in (I\times\Z_{\ge1})^{\op}},
\]
with maps from $d+1$ to $d$ given by restriction of the matching
data. In simplicial degree $m$ the terms stabilize at $(H_i)_m$
once $d\ge m$, so the strict limit is $G$. Each $\cs_d H_i$ is a
degreewise finite simplicial group. A boundary in dimension greater
than $d$ has a unique filler, since it contains the full
$d$-skeleton of the simplex. Thus $\pi_r(U\cs_d H_i)=0$ for
$r\ge d$, and $Y_{i,d}=B(U\cs_d H_i)$ is connected and $\pi$-finite.
Its bisimplicial bar construction consists of finite sets, so
$\Delta Y_{i,d}\simeq\BG{(\cs_d H_i)}$ naturally by realization.
Equation~\eqref{eq:strictBG} proves (iv) with an index set still
of size at most $\kappa$.

Finally, given (iv), use \eqref{eq:construction} over the given poset
itself. For $G_i=\widehat{LK_i}$, evaluation of \eqref{eq:stage} at
$*$ shows that each $\pi_r(UG_i)$ is finite. By \eqref{eq:compactpi}
the Moore quotient $\pi_r(UG)$ is topologically the limit of these
finite groups, hence a closed subspace of a product of at most
$\kappa$ finite sets. Proposition~\ref{prop:BG} gives (ii).

For a countable directed set enumerate its members with repetitions
allowed. At each step choose an index above the next listed member
and the preceding choice. The resulting sequence is cofinal, so its
opposite computes the same inverse limit.
\end{proof}

\section{Realization by finite covers}\label{sec:mark}

How can a first-order structure remember a simplicial group $G$?
For a finite set $F$ of vertices let $EF$ be the nerve of the groupoid
with object set $F$ and exactly one arrow between any two objects.
Its $j$-simplices are the strings in $F^{j+1}$, with repetitions allowed.
We shall build a theory in which naming the vertices in $F\ne\oo$
gives a classifying space with just one possibly nonzero homotopy group,
namely
\[
             H(F)=\Hom_{\sSet}(EF,UG)
\]
in degree one. Forgetting some of the names restricts the strings on
which a label is defined. We will see that these restriction maps
recover $BG$, including the information that would be lost by
retaining only the homotopy groups of $G$.

\subsection{Forgetting the names}

Write $[q]=\{0,\ldots,q\}$. The distinction between an ordered list of
distinct vertices and a string in its entries will be important.
Only the former serves as a list of names. The strings describe the
fibres over those names.

\begin{lemma}[Marking distinct elements]\label{lem:mark}
Let $V$ be a functor from a category $\mathcal D$ to sets and injections.
For each object $M$, specify a nonempty collection of nonempty ordered
lists of distinct elements of $V(M)$, closed under nonempty sublists
and preserved by arrows. Suppose that, given any finite collection of
such lists in $M$, one can prepend a common new element to them all
and obtain lists in the collection. Let $\mathcal D_q$ consist of
objects marked by an allowed list of length $q+1$ and arrows preserving
the marks in order. Then forgetting the marks gives an equivalence
\[
             \ff{[q]\longmapsto B\mathcal D_q}\longrightarrow B\mathcal D .
\]
\end{lemma}
\begin{proof}
In nerve degree $k$ fix a string $M_0\to\cdots\to M_k$. The first list
determines all subsequent lists, so the semisimplicial fibre is the
set of allowed lists in $M_0$, with faces given by deletion. Prepending
a common element cones off any finite subcomplex. The nonempty
realization is therefore weakly contractible. Realize first in the list
direction and then in the nerve direction.
\end{proof}

An infinite definable sort supplies such lists. For models in sheaves over
a nonempty ED space $S$, use global sections and require the marks to be
distinct at every point. To avoid finitely many sections, choose a fresh
element at each stalk and lift it locally. The inequalities persist on a
neighbourhood by decidability of equality. A finite clopen partition
subordinate to this cover patches the local lifts into a single section.

The following consequence explains why naming even one vertex can
simplify a calculation. It also quantifies the error when the marked
spaces still have higher homotopy.

\begin{prop}\label{prop:range}
Let $V$ be an infinite parameter-free definable sort of a complete stable
theory $T$. In degree $q$ form the groupoid $\mathcal A_q$ of algebraic
closures in imaginaries of ordered lists $\mathbf a$ of $q+1$ distinct
elements of $V$. Use elementary bijections preserving the list, and
restrict to sublists for the face maps. Put $Y=\ff{B\mathcal A_\bullet}$.
There is a comparison $B_T\to Y$ inducing isomorphisms through degree
$n\ge2$ if, for every such list,
\begin{equation}\label{eq:range}
       \pi_i B_{\operatorname{Th}(M,\mathbf a)}=0
       \qquad (2\le i\le n-q).
\end{equation}
In general there is an exact sequence
\[
   0\longrightarrow K_V\longrightarrow\pi_2 B_T
      \longrightarrow\pi_2Y\longrightarrow0 .
\]
Here $K_V$ is generated by the images of $\pi_2 B_{\operatorname{Th}(M,a)}$
under forgetting a single mark $a\in V$, with transport along all
paths to the chosen basepoint.
\end{prop}
\begin{proof}
Use the closures inside the marked models, retaining the ambient model
as an index for each copy so that restriction is strict. In degree $q$
the space of marked models splits according to the complete type of
$\mathbf a$. Each part is connected by joint embedding, as is the
corresponding part of $B\mathcal A_q$. Sending a marked model to the
closure of its marks induces on loops the restriction map
\[
   \Gal(T,\mathbf a)\longrightarrow\Aut(\acl(\mathbf a)/\mathbf a).
\]
Indeed, in the description by monster automorphisms of \cite{CCY},
a representative acts on the closure by its restriction. This map is
an isomorphism by stability \cite{CLPZ}. The target is the classifying
space of a groupoid in each degree, so we have the levelwise
$1$-truncation. Realizing and using Lemma~\ref{lem:mark} gives the
comparison.

Count a map as $k$-connected if it induces isomorphisms below $k$
and a surjection in degree $k$. The level maps are $2$-connected,
and under \eqref{eq:range} they are
$\max(2,n+1-q)$-connected in degree $q$. A relative cell of dimension
$r$ in that degree contributes a cell of dimension $r+q$ to the
realized comparison. To see this, pass to levelwise mapping cylinders
and start with the whole source. Attach the cylinders in order of
increasing $q$. If $(C_q,D_q)$ is the cylinder relative to its source,
the attaching pair is
\[
 \big(C_q\times\Delta^q,\,
 D_q\times\Delta^q\cup C_q\times\partial\Delta^q\big).
\]
A relative CW approximation of $(C_q,D_q)$ may be used in this
homotopy pushout. Each replacement is local to one attaching step,
so the choices of CW approximations need no compatible face maps.
For a $k$-connected level map its relative cells
have dimension at least $k+1$. Under \eqref{eq:range} all contributions
therefore have dimension at least $n+2$.

Without the vanishing hypothesis only $q=0$ contributes relative
three-cells. In that degree construct the truncation by attaching
three-cells along generators of $\pi_2$ in each component and then
cells of dimension at least four. In the realization the three-cells
kill exactly the subgroup generated by their attaching classes and
all changes of basepoint. The augmentation of Lemma~\ref{lem:mark}
identifies these attaching maps with forgetting one vertex.
\end{proof}

For an arbitrary theory the argument with levelwise $1$-truncations
still works if one uses the fundamental groupoids of the marked
categories. In our construction these groupoids will be computed
directly, including over ED spaces. We first check that using all
strings in the named vertices has the desired homotopy type.

\begin{lemma}\label{lem:frames}
For a Kan complex $Y$ the inclusions of the weakly increasing strings
$\Delta^q\subset E[q]$ give a trivial Kan fibration of simplicial sets
\[
   R(Y)\longrightarrow Y,\qquad
   \Hom_{\sSet}(E[q],Y)\longrightarrow
   \Hom_{\sSet}(\Delta^q,Y).
\]
For a simplicial group this is a homomorphism.
\end{lemma}
\begin{proof}
The simplicial operators on $R(Y)$ are given by precomposition.
Write $D_q=\bigcup_i E([q]\setminus\{i\})$ inside $E[q]$.
A lifting problem against $\partial\Delta^q\hookrightarrow\Delta^q$
asks for extension of a map to $Y$ from $D_q\cup\Delta^q$ to $E[q]$.
The intersection $D_q\cap\Delta^q$ is $\partial\Delta^q$.
Its inclusion into $D_q$ is a weak equivalence by gluing the faces,
since each corresponding nonempty intersection is a simplex on one
side and a contractible groupoid nerve on the other. Thus adjoining
$D_q$ to $\Delta^q$ along this intersection preserves contractibility.
As $E[q]$ is contractible too, the inclusion of the union is an
acyclic cofibration. For $q=0$ it is the identity. The Kan condition
now gives the extension, and restriction respects pointwise products.
\end{proof}

\subsection{Torsors over tuples}\label{sec:theory}

Fix a simplicial profinite group $G$ with $w(G_j)\le\kappa$ for an
infinite cardinal $\kappa$. Put $G(S)=\cts(S,G_\bullet)$ degree by
degree. We can vary the theory $D$ of the vertex set $I$ while
keeping the fibres over it the same. We use four choices for $D$,
the infinite pure set, the dense linear order without endpoints, the
random graph and the generic linearly ordered simple graph. The last
is the Fra\"iss\'e limit of finite linearly ordered simple graphs.
Every adjacency pattern on a finite set occurs in every cut of that
set. In each of the four cases the one-point extension property gives
quantifier elimination.

\begin{prop}[Realization by finite torsors]\label{prop:realize}
For each of these choices the construction below gives a complete theory
$\TG(D)$ in a language of size at most $\kappa$ and an equivalence
natural in ED spaces $S$,
\begin{equation}\label{eq:cover}
                 \cB_{\TG(D)}(S)\simeq B G(S).
\end{equation}
Over the pure set the theory $\TG$ is stable. When $\kappa=\aleph_0$
this many-sorted theory is $\omega$-stable and categorical in every
infinite total cardinality. For all four choices, if $G$ is
$d$-coskeletal for some $d\ge1$ and finite in each degree, a finite
one-sorted language suffices.
\end{prop}

For $j\ge0$ and an open normal subgroup $U$ of $G_j$, introduce a sort
with projections to the vertices,
\[
                  P_{j,U}=I^{j+1}\times G_j/U\longrightarrow I^{j+1}.
\]
Name all right translations by $G_j/U$. For each monotone
$\theta:[k]\to[j]$ and each open normal $V$ in $G_k$ for which
$\theta^*(U)\subseteq V$, include the map
\[
  P_{j,U}\longrightarrow P_{k,V},\qquad
  (\mathbf i,aU)\longmapsto(\mathbf i\theta,\theta^*(a)V).
\]
Taking $\theta=\id$ gives all quotient maps. These are all the
extra symbols. In particular no origin is named in a fibre. Call this
structure $M(I)$ the standard model, and take its complete theory.
The support of a fibre element is the set of entries of its vertex tuple.
A clopen subset of $G_j$ is a finite union of basic opens, so the
number of open normal subgroups, and hence the size of the language,
is at most $\kappa$.

\begin{lemma}\label{lem:coordinates}
Every set-model is isomorphic to a standard model. In these coordinates
an elementary embedding $M(I)\to M(J)$ is exactly a pair $(f,u)$
consisting of a base embedding $f:I\hookrightarrow J$ and an element
$u\in H(I)=\Hom_{\sSet}(EI,UG)$. On a fibre it acts by
\[
     (\mathbf i,aU)\longmapsto(f\mathbf i,u(\mathbf i)aU).
\]
The composition law is
\begin{equation}\label{eq:compose}
                (g,v)(f,u)=(gf,(Ef)^*v\cdot u).
\end{equation}
\end{lemma}
\begin{proof}
In a standard model, fix the labels of the free variables in a formula.
The remaining conditions are formulas on the base. For a quantified
variable in $P_{j,U}$, an existential quantifier becomes a quantifier
over $j+1$ vertices and a finite disjunction over $G_j/U$. This
translation proves elementary equivalence for all the standard models
and elementarity of each $(f,1)$.

In any model each fibre is a torsor for the indicated finite group.
An isomorphism with the standard model on its base amounts to choosing
origins that are preserved by every operator map. The equations expressing
this requirement are closed in the product of the finite fibres.
For any finite set of equations, record the equality pattern of the
finitely many vertices involved. The assertion that every such tuple
admits origins solving these equations is first-order and holds in
the standard model. Compactness gives simultaneous origins. The
equivariance of the operator maps, also first-order, now gives the
isomorphism.

An embedding must commute with all right translations, so its action
on a fibre is left multiplication in coordinates. For each
$\mathbf i\in I^{j+1}$ the quotient maps make the multipliers a single
element $u(\mathbf i)\in G_j$. Given $\theta$ and $V$ as above, take
$U=(\theta^*)^{-1}(V)$. Commutation with this operator map says
$u(\mathbf i\theta)=\theta^*u(\mathbf i)$ modulo $V$. Varying $V$
gives the simplicial identity. Conversely any such $u$ acts by an
automorphism of the source, followed by the elementary map $(f,1)$.
Applying the two multipliers in order gives \eqref{eq:compose}.
\end{proof}

Over a pure set all permutations of vertices lift with the labels
unchanged. For a parameter set of infinite size $\lambda$, the union of
its supports has size at most $\lambda$. In a monster model, orbits of
finite tuples of specified sorts under permutations fixing this union
pointwise are determined by equalities among vertices and with the
union, together with finitely many labels. There are at most $\lambda$
such orbits, hence at most $\lambda$ complete types in those sorts.
This proves stability and, for countable language, $\omega$-stability.
The same permutations show that the vertex sort is strongly minimal
with trivial geometry. In a countable language the total cardinality of
$M(I)$ is $|I|$, so Lemma~\ref{lem:coordinates} gives the asserted
categoricity.

If $G$ is $d$-coskeletal with $G_0,\ldots,G_d$ finite, keep only the
full torsors $P_{j,1}$ for $0\le j\le d$ and all operators between them.
The label conditions now specify precisely a map $\sk_d EI\to UG$,
which extends uniquely to $EI$ by coskeletality. The same proof of
Lemma~\ref{lem:coordinates} applies. The finitely many sorts can be
coded by a partition of one sort, replacing functions by their graphs.
This coding works in sheaves as well.

\begin{remark}\label{rem:correction}
In the truncated language a full higher fibre is the finite limit
of the lower full fibres specified by the coskeleton over its tuple.
This can be checked in standard coordinates, where both the operators
on labels and the origins are explicit. To recover a quotient fibre
one must also divide by the subgroup of named translations, a definable
quotient in imaginaries. The truncated construction uses only full
fibres.
\end{remark}

\subsection{Choosing coordinates in families}\label{sec:calculation}

To prove \eqref{eq:cover} we need coordinates that vary continuously
over a nonempty ED space $S$. A sheaf of vertices need not be constant.
It suffices to find enough elementary submodels whose vertex sheaves
are constant and whose torsors admit simultaneous origins.

Let $\cC(S)$ consist of standard models with constant countably
infinite vertex sheaf $I$. Allow all countably infinite index sets in
a fixed small universe, or pass to a skeleton. The relations on $I$ may
vary with $s\in S$, subject to clopen truth sets on fixed tuples and
the axioms of $D$ at each stalk. Quantifier elimination on the base and
the finite-label translation give clopen truth sets for all formulas
on local tuples, relative to their domains. Thus we obtain models of
the Boolean Morleyization. By Lemma~\ref{lem:coordinates} a morphism
consists of base embeddings $f_s$ with $s\mapsto f_s(i)$ locally constant
for every $i$, together with a label
\[
                  u:EI\longrightarrow G(S).
\]
Indeed continuity in every finite quotient is exactly continuity in
the profinite group. Formula~\eqref{eq:compose} applies pointwise,
since on any fixed input tuple the indices in the intermediate model
vary locally constantly. This identifies $\cC(S)$ with a full
subcategory of the sheaf models up to the choice of copies.

\begin{lemma}\label{lem:cofinal}
Inclusion induces an equivalence
$B\cC(S)\simeq\cB_{\TG(D)}(S)$ natural under pullback.
\end{lemma}
\begin{proof}
Fix a sheaf model $M$. In the comma category of objects of $\cC(S)$
mapping to $M$ all arrows into $M$ are monic. An inclusion of images
induces a unique arrow, elementary on stalks, so this category is
equivalent to the poset of images. Moreover the vertex image determines
the others. Over each tuple in it the embedding takes a finite fibre
onto a fibre of the same size. We show that this poset is nonempty
and directed.

Start with any countable list of global vertex sections, possibly
empty. For an upper bound of two images start with the images of the
constant indices of both models. These generate the two vertex
subsheaves locally. Add a sequence of everywhere pairwise distinct
sections by the argument following Lemma~\ref{lem:mark}. For each
finite tuple from the list and each one-point extension axiom for $D$,
choose a witness on the clopen where its antecedent holds. Patch local
witnesses by a finite clopen partition, using a default section on
the complement. Adjoin these countably many sections and repeat for
$\omega$ stages. The subsheaf generated by the resulting list has
elementary base stalks by quantifier elimination.

Enumerate this last list once. At each point take its distinct values
in order of first appearance. Each fixed rank defines a continuous
section, since near any point the rank is determined by finitely many
clopen equality tests. This gives a map from a constant countably
infinite sheaf to the subsheaf, bijective on stalks.

Now take all fibres over tuples of this subsheaf. On each stalk this
is an elementary submodel by Lemma~\ref{lem:coordinates}, so the
Morleyized relations restrict to it. For a fixed tuple of indices and
a fixed fibre sort, the possible origins form a finite locally constant
sheaf. Indeed the finitely many elements of a stalk extend locally to
pairwise distinct sections and exhaust all nearby fibres. Its total
space is compact Hausdorff. In the product of these spaces over $S$,
impose the closed equations for simultaneous origins. The resulting
compact Hausdorff space maps onto $S$ by the set-model argument on
each stalk. By projectivity of $S$ \cite{Gleason} it admits a section.
The section supplies the required coordinates on the submodel.

This proves directedness and nonemptiness. The dual of Quillen's
Theorem~A \cite{Quillen} gives the equivalence. The inclusion commutes
with pullback, which suffices for naturality regardless of the choices
made in the comma categories.
\end{proof}

\subsection{The effect of a nonempty list of names}

Mark $q+1$ everywhere distinct sections in $\cC(S)$ to form $\cC_q(S)$.
A list carries a pattern, the induced base structure on $[q]$. Write
$X_q(D)$ for the finite set of possible patterns, including every linear
order when there is an order and every simple graph when there is a
graph. Define
\[
 X_q(D,S)=\cts(S,X_q(D)),\qquad H_q(S)=\Hom_{\sSet}(E[q],G(S)).
\]
Regard the pattern set as a discrete category and write $\mathbf b H$
for the one-object category of a group $H$. Restricting to the marks
gives a functor
\begin{equation}\label{eq:restriction}
 \rho_q:\cC_q(S)\longrightarrow X_q(D,S)\times\mathbf b H_q(S).
\end{equation}
For marks $\alpha_s:[q]\hookrightarrow I$ the label of $(f,u)$ restricts
to $u_s E\alpha_s$. Since $f_s$ carries the marks to the target marks,
\eqref{eq:compose} gives functoriality. Forgetting entries commutes
with these functors.

\begin{prop}\label{prop:relative}
For every $q\ge0$ the map $B\rho_q$ is an equivalence.
\end{prop}
\begin{proof}
Fix $\xi\in X_q(D,S)$. The full subcategory in which the marks are
constant indices $F=[q]\subset I$ is equivalent to the entire category
over $\xi$. Indeed the ordered list of marks is locally constant and
can be moved to these indices by relabelling on a finite clopen
partition. Choose a countable base model $J$ containing $F$, constant
on each clopen where $\xi$ takes a given value and realizing that
pattern. Let $r:J\to F$ fix $F$ and send all other vertices to $0$.
A section $s$ of $\rho_q$ over this pattern uses the object $M(J)$
and sends $a\in H_q(S)$ to $(\id_J,(Er)^*a)$.

It suffices to construct an endofunctor $W$ and natural transformations
\[
                 \id\longrightarrow W\longleftarrow s\rho_q .
\]
On the base we need embeddings of $I$ and $J$ into $W(I)$ agreeing on
$F$. For the labels we need a natural set map $b_I:W(I)\to I$ extending
the identity on $I$ and $r$ on $J$. It need not preserve any relation.

First take the union of $I$ and $J$ with intersection $F$. Put no
edges between the two parts outside $F$. In an ordered base put the
$I$ part of each cut of $F$ before the $J$ part in that cut. This
construction respects embeddings fixing $F$. For the pure set and
dense order it already gives a model. In the latter case any two
points in different parts of the same cut have a third between them
in the first part, since that part has no greatest element.

For either graph complete the union by the following construction.
At each stage, for every nonempty ordered tuple of distinct old
vertices and every bit pattern on the tuple, add a vertex adjacent
to exactly the indicated old vertices. Put no edges among the new
vertices. In the ordered case add one such vertex for each cut of the
sorted tuple. For the first cut insert it immediately before the least
entry. For every other cut insert it immediately after the left
endpoint. Within each block inserted at a given side of an old vertex,
order the new vertices lexicographically by tuple length, tuple in
the old order, bit pattern and cut index. Embeddings of the old
structures preserve the order of blocks and the order within them.
Iterating for $\omega$ stages realizes every required extension, since
interval bounds may be included in the tuple. The indices form a fixed
countable set at each stage. A relation on any fixed tuple requires
only finitely many earlier tests, so it varies on clopens, and the
induced embeddings vary locally constantly on each index.

Define $b_I$ as prescribed on the original union. Send each added
vertex recursively to the image under $b_I$ of the first entry of its
indexing tuple. For a base embedding $f$ fixing $F$ we then have
$b_{I'} W(f)=f b_I$, where $I'$ is the target. On $(f,u)$ take the
induced embedding $W(f)$ with label $(Eb_I)^*u$. The displayed
naturality proves the composition rule. The two inclusions with
identity labels give the desired transformations, since their
restrictions of this label are $u$ and $(Er)^*(u|_{EF})$, respectively.
The auxiliary section was chosen for fixed $S$ and $\xi$.
The equivalence itself is induced by $\rho_q$, which is natural in $S$.
\end{proof}

\subsection{Recovering the simplicial group}

The pattern sets extend from faces to a simplicial set. For a monotone
map pull back adjacency, giving no edges between repeated entries.
In a pulled-back order break ties by index order. Breaking ties twice
agrees with breaking them for the composite by monotonicity. The
face-only realization contracts by prepending an isolated vertex,
placed first if there is an order. Indeed this operation has zeroth
face the given pattern and commutes with deletion of old entries.

For a simplicial set the comparison from face-only to ordinary
realization is a weak equivalence. One can check it on representable
simplices and use skeletal gluing, since the face-only realization
of the weakly increasing strings in $[q]$ contracts by prepending $0$.
Apply the comparison in each nerve degree of \eqref{eq:restriction}.
Lemmas~\ref{lem:cofinal} and~\ref{lem:mark}, Proposition~\ref{prop:relative}
and preservation of finite products by simplicial realization give
\[
 \begin{aligned}
    \cB_{\TG(D)}(S)
     &\xleftarrow{\;\sim\;} B\cC(S)
      \xleftarrow{\;\sim\;}\ff{B\cC_\bullet(S)}\\
     &\xrightarrow{\;\ff{B\rho_\bullet}\;}
       \ff{X_\bullet(D,S)\times B H_\bullet(S)}
      \xrightarrow{\;\sim\;} B R(G(S))
      \xrightarrow{\;\sim\;} B G(S).
 \end{aligned}
\]
The last equivalence uses Lemma~\ref{lem:frames} for the simplicial
group $G(S)$. All maps of the comparison, including the projection
away from the pattern set, commute with pullback. In particular
the choices used to prove that each arrow is an equivalence need
not be functorial. Extend the comparison to the empty test by taking
each intermediate value there to be terminal. The two end values
are already terminal up to equivalence, so this extension is natural. This proves
Proposition~\ref{prop:realize}. In particular Proposition~\ref{prop:BG}
identifies the groups at the standard basepoint as
\[
        \pi_i\big(\cB_{\TG(D)}(S)\big)\cong
        \cts(S,\pi_{i-1}(UG))\qquad(i\ge1),
\]
using the profinite Moore quotient topology, including on $\pi_0(UG)$.

\begin{cor}\label{cor:params}
In the pure theory, naming the vertices of a nonempty finite set $F$
gives an aspherical space
\[
        \cB_{\operatorname{Th}(M,F)}(S)\simeq
        B\cts(S,H(F)),\qquad H(F)=\Hom_{\sSet}(EF,UG).
\]
In particular $\Gal(\TG,F)\cong H(F)$. Forgetting names acts by
restriction, and face-only realization of this diagram recovers
$\cB_{\TG}$.
\end{cor}
\begin{proof}
Include the named sections in the starting list of
Lemma~\ref{lem:cofinal}. There is only one pattern in
Proposition~\ref{prop:relative}. Give $H(F)$ the closed subgroup
topology in the product of the groups $G_j$ indexed by the simplices
of $EF$. After ordering $F$, the continuous $S$-points are precisely
$H_{|F|-1}(S)$. Evaluate at the point and use \cite{CCY} for the
Lascar group. We identify its action directly in Section~\ref{sec:boundary}.
\end{proof}

\subsection{One sort and the size of the language}

\begin{lemma}[One sort]\label{lem:onesort}
The pure vertex theory of Proposition~\ref{prop:realize} admits a
one-sorted stable replacement with the same language bound and the
same condensed classifying space. In countable language the replacement
is $\omega$-stable.
\end{lemma}
\begin{proof}
Finitely many sorts were treated in Section~\ref{sec:theory}. For
infinitely many, take the disjoint union $D(M)$ of the sorts with
one unary predicate for each, and use typed relations, including the
graphs of all functions. Write $T'$ for the complete theory of this
structure. Restriction to the named sorts defines a functor $R$ on
models of $T'$ by relativization of formulas. A model $N$ of $T'$ may
contain elements in no named sort. Nevertheless
\[
                   RD(M)\cong M,\qquad DR(N)\hookrightarrow N
\]
are natural, and the second map is elementary.

Indeed each formula mentions only finitely many sorts, counting also
the argument sorts of its relation symbols. In this reduct their
complement is an infinite pure set, even in $DR(N)$. Splitting each
quantifier over this finite partition expresses the formula, for fixed
parts of the free variables, as a Boolean combination of typed formulas
and equality formulas on the complement. This proves elementarity
and shows that $D$ preserves the theory and elementary embeddings.
For types, each finite tuple has entries in specified named sorts or
outside all of them. The latter add only equality data. Together with
the typed bounds above this gives stability and the asserted countable
case.

In sheaves use the coproduct for $D$. In this coproduct the complement
of any finite list of predicates is the coproduct of the remaining
sorts. The same formula decomposition supplies the Morleyized
interpretation, and the natural inclusion is elementary on stalks.
We never need the complement in $N$ of the union of \emph{all} the
predicates to be open. Both functors and the comparison maps commute
with inverse image. They induce inverse equivalences on classifying
spaces, naturally in the test object.
\end{proof}

\begin{proof}[Conclusion of Theorem~\ref{th:class}]
Theorem~\ref{th:A} gives \textup{(i)}$\Rightarrow$\textup{(ii)}.
Proposition~\ref{prop:tower} identifies \textup{(ii)}, \textup{(iii)}
and \textup{(iv)} and gives the sequence for a countable bound.
Proposition~\ref{prop:realize} over the pure set and
Lemma~\ref{lem:onesort} give \textup{(iii)}$\Rightarrow$\textup{(i)}.
A path at the point test between the image of a chosen basepoint and
the prescribed basepoint makes each equivalence pointed. Such a path
exists by connectedness.
\end{proof}

\begin{cor}\label{cor:ordinary}
The ordinary homotopy types $B_T$ of complete stable theories are
exactly the limits in spaces of small cofiltered systems of pointed
connected $\pi$-finite spaces. For fixed $n\ge2$ the possible
condensed $\pi_n$ are all profinite abelian groups, and in countable
languages precisely the second countable ones.
\end{cor}
\begin{proof}
Evaluation at $*$ preserves limits and sends $\Delta X$ to $X$.
This gives one direction by Theorem~\ref{th:class}\textup{(iv)}.
For the other apply Theorem~\ref{th:strict} to the corresponding
condensed limit and realize its group by Proposition~\ref{prop:realize}.
For the assertion about one group apply the classification to
$K(\ul A,n)$ for a profinite abelian group $A$.
\end{proof}

\begin{cor}[Least infinite bound]\label{cor:least}
For $Y$ in the stable range the least infinite bound on the size
of a stable realizing language is
\[
       \lambda(Y)=\max\{\aleph_0,\ \sup_{n\ge1}w(\pi_nY)\}.
\]
It is also the least infinite bound on the weights in a strict
presentation and on the number of stages in a presentation as in
Theorem~\ref{th:class}\textup{(iv)}.
\end{cor}
\begin{proof}
Condition \textup{(ii)} of Theorem~\ref{th:class} holds for precisely
the infinite cardinals $\kappa\ge\lambda(Y)$. The other three
conditions therefore have the same least infinite bound.
\end{proof}

At $\lambda(Y)=\aleph_0$ this calculation leaves a further question.
When can we use finitely many symbols?

\section{Finite languages and constant spaces}\label{sec:realize}

There are two different finiteness questions. To use only finitely
many of the torsors in Section~\ref{sec:theory} we need to bound their
degrees as well as their sizes. To ensure that a family carries no
more information than a constant condensed space we need a finiteness
condition in each degree separately.

\subsection{Realization with finitely many symbols}

\begin{theorem}\label{th:real}
For every connected $\pi$-finite space $X$ there is a totally
categorical theory $T$ in a finite one-sorted language such that
$\cB_T\simeq\Delta X$. In particular $B_T\simeq X$.
\end{theorem}
\begin{proof}
Apply Ellis's theorem \cite[p.~501]{Ellis} to a connected CW model of $X$.
It gives a simplicial group $G$ finite in each degree with $BG\simeq X$.
Choose $d\ge1$ so that $\pi_i G=0$ for $i\ge d$. The map
$G\to\cs_dG$ induces isomorphisms on $\pi_i$ for $i<d$, since both
representatives and homotopies use only simplices of dimensions
at most $d$. For $i\ge d$ the target has trivial $\pi_i$ by the
boundary filling property of the coskeleton. Thus $B(\cs_d G)\simeq X$.

Apply Proposition~\ref{prop:realize} over the pure set to this
coskeleton. Only the finitely many full torsors through degree $d$
are required. The finite partition coding preserves the size of
each infinite model, and the vertex set determines it up to isomorphism.
Each set in the bisimplicial bar construction is finite, so taking
continuous maps into it on ED tests gives its constant condensed set.
Realization gives $\Delta X$.
\end{proof}

For instance, take the homotopy fibre of
$K(C_2,2)\to K(C_2,4)$ representing $x^2$, where $x$ is the fundamental
class. Pullback to $\mathbb{CP}^{\infty}$ by reduction modulo two
shows that $x^2\ne0$. The fibre has just $\pi_2=\pi_3=C_2$ and its
Postnikov invariant is $x^2$. Both this space and the product of
the two Eilenberg--Mac Lane spaces occur in Theorem~\ref{th:real}.

\subsection{When the comparison from the constant space is an equivalence}

\begin{theorem}\label{th:constant}
For a pointed connected space $X$ the following are equivalent.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\Delta X\simeq\cB_T$ for a complete stable theory $T$.
\item Each $\pi_n X$, $n\ge1$, is finite.
\item $\Delta X\simeq\cB_T$ for a countable many-sorted
$\omega$-stable theory $T$ categorical in every infinite total
cardinality.
\end{enumerate}
\end{theorem}
\begin{proof}
The functor $\Delta$ preserves finite limits and truncations, as one
sees from the filtered colimit over finite clopen partitions. Thus
$\pi_n(\Delta X)=\Delta(\pi_nX)$. If $\Delta A\cong\ul P$ for a set
$A$ and a profinite set $P$, take an ED compactum mapping onto $P$.
The corresponding locally constant function into $A$ is surjective
by evaluation at points and has finite image by compactness. Hence
$A$ is finite. Now Theorem~\ref{th:A} gives (a) $\Rightarrow$ (b).

Under (b) the homotopy groups of $\Delta X$ are represented by finite
discrete groups. Theorem~\ref{th:class} gives a simplicial profinite
group with second countable terms. Using the pure vertex construction
in Proposition~\ref{prop:realize} gives (c), which implies (a).
\end{proof}

For example $\prod_{m\ge2}K(C_2,m)$ occurs. The identity
$\Delta X\simeq\lim_m\Delta\tau_{\le m}X$ follows here from truncation
and convergence of the Postnikov tower on ED tests. Commutation of
$\Delta$ with general inverse limits would be false. Also, the
one-sorted coding of infinitely many predicates in
Lemma~\ref{lem:onesort} allows an additional set of arbitrary size
outside the named predicates. This is why we specify the many-sorted
language in (c).

\begin{cor}\label{cor:constancy}
For stable $T$ the natural map $\Delta B_T\to\cB_T$ is an equivalence
exactly when all the groups $\pi_n B_T$ are finite.
\end{cor}
\begin{proof}
Necessity follows from Theorem~\ref{th:constant}. For sufficiency,
a finite representing group has the discrete topology. On each
homotopy group the counit of $\Delta\dashv(-)(*)$ therefore identifies
locally constant maps with continuous maps. Both spaces are connected
on each ED test, so the counit is an equivalence.
\end{proof}

\begin{cor}\label{cor:smallordinary}
A connected space with countable homotopy groups occurs as $B_T$
for a stable $T$ if and only if every group is finite. In that case
every stable realization has $\cB_T\simeq\Delta B_T$, and one can take
$T$ countable and $\omega$-stable.
\end{cor}
\begin{proof}
Corollary~\ref{cor:card} rules out every countably infinite group,
even in uncountable languages. Apply Theorem~\ref{th:constant} and
Corollary~\ref{cor:constancy}.
\end{proof}

\subsection{Varying the theory on the vertices}

Some restrictions survive the loss of stability. For example, even
the circle fails to occur for a complete first-order theory.

\begin{prop}\label{prop:arbitrary}
For every complete theory $T$, $\pi_1B_T$ is either finite or of
cardinality at least $2^{\aleph_0}$.
\end{prop}
\begin{proof}
Let $m$ enumerate a small elementary submodel. On the realizations of
$\tp(m/\oo)$, Lascar equivalence is bounded and invariant. It is a
countable union of type-definable relations, since it is the union of
the conditions of Lascar distance at most $k$ for finite $k$.
Indeed, extending a pair to an indiscernible sequence is expressed
by projecting a partial type. Finite chains of such pairs give
further projections of closed subsets of compact type spaces. Thus
the relation belongs to the class $\mathcal A(\text{type-definable})$
of \cite{KPR}. The conventions of \cite[p.~9]{KPR} allow tuples
of any small length, and \cite[Corollary~5.2]{KPR} applies in arbitrary
languages. It gives the dichotomy for the quotient.
The automorphism group acts transitively on the realizations and the
stabilizer of $m$ belongs to the subgroup generated by model
stabilizers. Consequently the quotient is a torsor for $\Gal(T)$.
Use \cite[Theorem~3.4 of the preprint]{CCY}.
\end{proof}

For abstract elementary classes all homotopy types can occur
\cite{AEC}. Within first-order logic the cyclic order already shows
that Proposition~\ref{prop:arbitrary} has no general counterpart in
degree two. We can also ask the converse question. If the invariant
occurs for a stable theory, what does it tell us about the stability
of another theory realizing it?

\Needspace{14\baselineskip}
\begin{cor}\label{cor:divides}
Every $Y$ in Theorem~\ref{th:class} has realizations in languages of
size at most $\kappa$ with each of the following combinations of
properties. For $Y=\Delta X$ with $X$ connected and $\pi$-finite
all four realizations may be taken $\omega$-categorical in finite
one-sorted languages.
\begin{center}
\begin{tabular}{lccc}
\toprule
Vertex structure & Stable & NIP & Simple\\ \midrule
Pure set & yes & yes & yes\\
Dense linear order & no & yes & no\\
Random graph & no & no & yes\\
Generic ordered graph & no & no & no\\ \bottomrule
\end{tabular}
\end{center}
\end{cor}
\begin{proof}
Keep $G$ fixed and apply Proposition~\ref{prop:realize} to each vertex
theory. A finite fragment of the expansion is interpretable in the
base with finitely many parameters for the labels. Any formula
witnessing the order property, the independence property or the tree
property lies in such a fragment. Thus the positive entries follow
from the corresponding base properties. For simplicity of the random
graph see \cite[Example~2.11(3)]{Hart}. In the dense order, quantifier
elimination makes every formula a Boolean combination of comparisons.
For a fixed formula and $k$ parameter tuples the possible truth
patterns grow at most polynomially in $k$, by counting positions of
the free coordinates among the parameter entries. This gives NIP.
The negative entries have witnesses on the vertex sort. Arbitrary adjacency
patterns witness the independence property. The order gives the
strict order property, hence failure of simplicity.

In the $\pi$-finite case use the coskeleton of Theorem~\ref{th:real}.
The finite coding preserves the interpretations. Uniqueness of the
countable model follows from back-and-forth on the base and
Lemma~\ref{lem:coordinates}.
\end{proof}

All four theories have the same space of models up to groupoid
completion on each test. We next return to the pure set, where even
the type of one vertex has a homotopy interpretation.

\Needspace{9\baselineskip}
\section{The generic vertex and its algebraic closure}\label{sec:boundary}

For an arbitrary stable theory the faces in \eqref{eq:introgroup}
are models. In the pure vertex construction each such face can be
replaced, for the purpose of computing the higher groups, by the
algebraic closure of a finite set of vertices. We will compute both
sides of this assertion. This also relates the system of torsors
to the polygroupoids used to study higher uniqueness
\cite[\S4]{GKK0}.

In this section and the next, $\TG$ is the pure many-sorted theory of
Section~\ref{sec:theory}, or the finite truncation there when $G$ is
coskeletal. We work before the one-sorted coding of infinitely many
sorts. Take a monster $\frC=M(I)$ in standard coordinates. From now
on put $B_0=\acl(\oo)$, and let $p$ be the generic type of a vertex
over $B_0$. This type is stationary. The vertex sort is strongly
minimal with trivial geometry, so its independent finite sequences
are exactly the lists of distinct vertices. For a set $F$ of vertices
put $C_F=\acl(F)$. Let $R_F$ consist of $F$ and all real elements of
fibres supported in $F$. We retain the notation
$H(F)=\Hom_{\sSet}(EF,UG)$ from Corollary~\ref{cor:params}.

\subsection{What a label fixes}

Each simplex of $G$ has all vertices in one component. Taking the
component gives a homomorphism to the constant simplicial group on
$\pi_0(UG)$. Denote its kernel by $G^\circ$. In particular $G^\circ$
is the identity component in the simplicial sense, defined by paths of
edges. Its terms are closed subgroups, since the maps to the profinite
Moore quotient in degree zero are continuous.

\Needspace{9\baselineskip}
\begin{lemma}\label{lem:imag}
For every nonempty small set $F$ of vertices,
$C_F=\dcl(R_F)$. For finite nonempty $F$ restriction gives
isomorphisms of topological groups
\[
             \Gal(\TG,F)\cong\Aut(C_F/F)\cong H(F).
\]
The subgroup fixing $B_0$ corresponds to the maps $EF\to UG^\circ$.
\end{lemma}
\begin{proof}
First take $F$ finite. Every real element of $R_F$ is algebraic over
$F$, and moving a vertex outside $F$ by pure permutations gives
infinitely many conjugates of any element supported there.
Every label on $F$ extends to the monster by a set retraction $I\to F$.
A label is determined by its action on $R_F$, since all finite quotients
separate points. In the truncated theory the full labels through the
truncation degree determine the rest.

We check that an automorphism $\sigma$ fixing $R_F$ pointwise fixes
every imaginary algebraic over $F$. Choose small infinite vertex sets
$U,V$ containing $F$ with $V\cap(U\cup\sigma U)=F$. Use $\sigma$ on
$U$ and the identity on $V$. This partial permutation extends to $I$.
The prescribed labels agree on $EF$ and hence define a map
$EU\cup EV\to UG$. The inclusion $EU\cup EV\hookrightarrow EI$ is
an acyclic cofibration, since the two contractible nerves intersect
in the contractible nerve $EF$. Extend the label by the Kan property.
The resulting $\tau$ agrees with $\sigma$ on $M(U)$ and fixes $M(V)$
pointwise. Both are elementary submodels containing $F$. Each of
$\tau,\tau^{-1}\sigma$ therefore fixes $C_F$ pointwise, proving the
claim. By homogeneity this gives $C_F=\dcl(R_F)$ for finite nonempty $F$.
For infinite $F$ each algebraic element uses only a finite subset of
parameters, which we may enlarge to a nonempty one.

The factorization also identifies the Lascar kernel over $F$, since
every elementary submodel containing $F$ contains $R_F$. Equivalently
one may use the stable Lascar group formula \cite{CLPZ}. Specifying
the image of a finite tuple of fibre elements tests just finitely many
label coordinates in finite quotients. These tests give the topology
on $H(F)$, and the isomorphisms are homeomorphisms.

It remains to identify the action on $B_0$. Suppose a monster
automorphism has label in $G^\circ$. Repeat the factorization with
$U,V$ disjoint, taking $V$ disjoint also from $\sigma U$. On each
of $EU,EV$ the prescribed map is homotopic to the constant identity
map, since the domain is contractible and the image lies in the
identity component. Extend that homotopy from $EU\amalg EV$ to $EI$,
starting with the constant map. This is possible by the homotopy
extension property for a monomorphism with Kan target. The same
factorization over $\oo$ proves that the automorphism fixes $B_0$.
In particular pure vertex permutations fix $B_0$.

Conversely let $Q$ be any continuous finite quotient of $\pi_0(UG)$.
Take the degree-zero torsors modulo the kernel of $G_0\to Q$. Relate
two of their elements if they are the endpoints of an element in
the degree-one torsor modulo the kernel of $G_1\to Q$. Include repeated
vertices. In coordinates this relation is exactly equality of the
$Q$-labels, because both face maps agree in $Q$ and $G_1\to Q$ is
onto. The finitely many classes are imaginaries in $B_0$. A label
acts on these classes by its component in $Q$, the same at all
vertices. In the truncated theory the two quotients exist in
imaginaries using the named translations. Since finite quotients
separate components, fixing $B_0$ forces the identity component.
A label on $F$ in that component extends within it by retraction.
\end{proof}

\subsection{Cycles and extensions of labels}

For $|F|=n\ge2$ choose a further vertex $v\notin F$. Following
\cite[\S1.2]{GKK}, define
\begin{align*}
 \partial F &=\dcl\Bigl(\bigcup_{i\in F}C_{F\setminus\{i\}}\Bigr),
 &D(F,v)&=\bigcup_{i\in F}C_{(F\setminus\{i\})\cup\{v\}},\\
 \widetilde F &= C_F\cap\dcl(D(F,v)),
 &\Gamma_n(p)&=\Aut(\widetilde F/\partial F).
\end{align*}
A pure permutation taking $v$ to a different choice and fixing $F$
acts trivially on $C_F$, so $\widetilde F$ is independent of $v$.
A label fixing every proper face and a label admitting an extension
trivial on the other facets are described, respectively, by
\begin{align}
 L_F&=\bigcap_{i\in F}\ker\big(H(F)\to H(F\setminus\{i\})\big),
     \label{eq:L}\\
 N_F&=\res_F\bigcap_{i\in F}
   \ker\big(H(F\cup\{v\})\to H((F\setminus\{i\})\cup\{v\})\big).
     \label{eq:N}
\end{align}
Both groups are closed, the second because it is the image of a
compact group.

\Needspace{8\baselineskip}
\begin{theorem}\label{th:gamma}
An ordering of $F$ gives isomorphisms of profinite groups
\[
 \Gamma_n(p)\cong L_F/N_F\cong\pi_{n-1}(UG)\cong\pi_n B_{\TG}
 \qquad(n\ge2),
\]
with the topology on the last group supplied by $\cB_{\TG}$.
\end{theorem}
\begin{proof}
By Lemma~\ref{lem:imag}, $L_F=\Aut(C_F/\partial F)$.
The pointwise stabilizer of $D(F,v)$ has image $N_F$ on $C_F$,
since every label on $F\cup\{v\}$ extends. Thus $C_F^{N_F}=\widetilde F$.
Conjugating by an extension of any label in $L_F$ preserves the
condition of being trivial on the other facets. It follows that
$N_F$ is normal in $L_F$, and $L_F$ acts on $\widetilde F$.
Every elementary permutation there over $\partial F$ extends to
the monster and preserves $C_F$ because $F\subseteq\partial F$.

As in Theorem~\ref{th:group}, a finite orbit detects each element
outside the kernel we want. If $l\in L_F\setminus N_F$, choose a
finite tuple $a$ of $R_F$ with $la\notin N_Fa$ by closedness. The
code of the finite set $N_Fa$ lies in $C_F$, is fixed over $D(F,v)$,
and is moved by $l$. Hence the kernel of restriction to $\widetilde F$
is $N_F$. Restriction is continuous on finite orbits and the quotient
is compact, giving the first topological isomorphism.

Order $F$ as $[n-1]$ and put $v$ last. In the simplicial group
$R(UG)_q=H([q])$ of Lemma~\ref{lem:frames}, condition \eqref{eq:L}
defines Moore cycles. In \eqref{eq:N} the intersection is the
normalized chain group in degree $n$, and $\res_F$ is its last face.
The quotient is therefore $\pi_{n-1}R(UG)$. Restriction to increasing
strings induces a continuous isomorphism to $\pi_{n-1}(UG)$, a
homeomorphism by compactness. Apply \eqref{eq:cover} and
Proposition~\ref{prop:BG} for the last identification.
\end{proof}

\section{Type homology and higher amalgamation}\label{sec:homology}

Goodrick, Kim and Kolesnikov \cite[Theorem~2.1]{GKK} identify
$H_n(p)$ with $\Gamma_n(p)$ under complete amalgamation through
degree $n+1$. For the vertex type we can compute the space of
simplices defining $H_n(p)$, even when amalgamation fails.
The answer explains why the two groups agree in the first nonzero
degree and why they may differ later. Numbering in references to
\cite{GKK} follows the preprint.

\subsection{Keeping the supports}

A $q$-simplex over $B_0$ has a support $s\subset\N$ of size $q+1$.
It is a functor on the subsets of $s$ to small algebraically closed
sets in the monster, with elementary arrows fixing $B_0$ and value
$B_0$ at $\oo$. The object at each singleton is the closure of one
vertex. At $t\ne\oo$ the images of these vertices form an independent
tuple indexed by $i\in t$, and their algebraic closure is the object at $t$.
Here independence means distinctness. With faces given by restriction
in the order of $s$, these are the closed independent $p$-functors
over $B_0$ of \cite[Definitions~1.1--1.4]{GKK}.
Write $\mathcal X(p)$ for the face-only realization of this
semisimplicial set. Its cellular chains give the type complex in
positive degrees, with differential the alternating sum of deletions.
Each individual functor is a generator, and changing its numerical
support changes the generator.

\begin{theorem}\label{th:homology}
For the generic vertex type of $\TG$ there is a weak equivalence
\[
       \mathcal X(p)\simeq BG^\circ\simeq\widetilde{B_{\TG}}.
\]
In particular $H_j(p)\cong H_j(\widetilde{B_{\TG}};\Z)$ for $j\ge1$.
\end{theorem}

\begin{proof}
We first separate the choices of vertices on each face from the
maps between the faces. We then remove the support indices by a
cofinality argument. The remaining simplicial set has a contractible
principal bundle whose group records the changes of coordinates.

\smallskip
\noindent\emph{The data of one functor.}
For a nonempty finite set $t$ put
$K(t)=\Hom_{\sSet}(Et,UG^\circ)$. These groups are contravariant in
all maps of finite sets. Let $L_j$ be the set of ordered lists of
$j+1$ distinct vertices in the monster. For each list choose a frame
from the closure of a reference list of the same length to the closure
of the given list, carrying entries to entries. Pure permutations
supply these frames and fix $B_0$. The restriction of such a permutation
to the reference closure depends only on the images of the listed
vertices by Lemma~\ref{lem:imag}.

At a singleton the vertex is unique. Its images give an ordered list
at each face $t$, so the chosen frames identify every object with a
reference closure. A structure arrow for $t\subseteq u$ maps onto the
closure of the indicated sublist inside the target, since it extends
to a monster automorphism. It factors as a label on the source followed
by the reference inclusion of positions with identity twist.
Lemma~\ref{lem:imag} and \eqref{eq:compose} give precisely the conditions
\begin{equation}\label{eq:transition}
 h_{t,u}\in K(t),\qquad h_{t,t}=1,\qquad
 h_{t,w}=h_{u,w}|_t\,h_{t,u}\quad(\oo\ne t\subseteq u\subseteq w).
\end{equation}
Conversely the lists at distinct faces may be chosen independently.
Transport the indicated arrows by the frames. The last identity
ensures functoriality, and no choice changes when we restrict to a
subdiagram.

Thus on a fixed support, identified in order with $[q]$, the functors
are $Y_q\times Z_q$, where
\[
   Y_q=\prod_{\oo\ne t\subseteq[q]} L_{|t|-1},
   \qquad Z_q=\{\text{systems satisfying \eqref{eq:transition} on }[q]\}.
\]
These face sets admit degeneracies. For $\alpha:[m]\to[q]$ monotone,
use
\[
   (\alpha^* h)_{t,u}=(\alpha|_t)^*h_{\alpha(t),\alpha(u)}.
\]
For the list at $t$ use the list at $\alpha(t)$ if $\alpha|_t$ is
injective, and a fixed list of length $|t|$ otherwise. These rules
compose, since a collision on $t$ persists after a subsequent map,
and an order-preserving injection merely relabels the list. Every
boundary in $Y$ extends by choosing the list at the top. Hence
$Y\to *$ is a trivial Kan fibration.

\smallskip
\noindent\emph{The numerical support.}
Let $\cP$ be the poset of nonempty finite subsets of $\N$.
For any simplicial set $W$, the realization with a separate copy of
$W_{|s|-1}$ for each support $s$ is equivalent to
\[
           \hocolim_{s\in\cP^{\op}} W_{|s|-1}\simeq |W|.
\]
Indeed the simplicial replacement for the homotopy colimit has flags
of subsets with one label on the largest subset. Nondegenerate
flags are strictly decreasing, with repetitions giving degeneracies.
This is the
barycentric subdivision of the supported realization, with the order
of the flags reversed. For the second equivalence the order-type
functor $\cP^{\op}\to\Delta^{\op}$ is final. The comma category
under $[r]$ consists of finite nonempty subsets labelled weakly
increasingly in $[r]$, with arrows given by restriction. For any finite
part, choose an index larger than all its indices and append it with
label $r$. The enlarged sets restrict naturally to the original sets
and to the new singleton. This contracts every finite part in the
comma category, proving weak contractibility. Applying the calculation
to $Y\times Z$ gives $\mathcal X(p)\simeq |Z|$.

\smallskip
\noindent\emph{The principal bundle.}
Form the simplicial groups
\[
   A_q=\prod_{\oo\ne t\subseteq[q]}K(t),\qquad
   K_q=K([q])=R(UG^\circ)_q .
\]
Use $(\alpha^* a)_t=(\alpha|_t)^*a_{\alpha(t)}$ for the operators
on $A$. Restriction to all faces embeds $K_\bullet$ into $A_\bullet$.
The map
\begin{equation}\label{eq:principal}
      A_q\longrightarrow Z_q,\qquad
      a\longmapsto\big((a_u|_t)a_t^{-1}\big)_{t\subseteq u}
\end{equation}
is simplicial and onto. A preimage of $h$ is $a_t=h_{t,[q]}^{-1}$.
Two preimages $a,a'$ differ by right multiplication by an element
of $K_q$, since $a_t^{-1}a'_t$ is obtained by restriction from
the top. Thus $Z=A_\bullet/K_\bullet$ as a simplicial set.

The quotient is a Kan fibration. For a horn of lifts over a simplex
of $Z$, choose any preimage of that simplex. The right multipliers
taking its faces to the prescribed lifts form a horn in $K_\bullet$.
Fill the horn there and multiply the chosen preimage on the right.
Also $Z$ is Kan. Lift a horn to $A_\bullet$ starting at a vertex,
using the acyclic cofibration of the vertex into the horn, and fill
it in the simplicial group $A_\bullet$. Project the filler.

A boundary in $A_\bullet$ specifies its entries at proper faces
and leaves the top entry free, so $A_\bullet$ is contractible.
The free action in \eqref{eq:principal} therefore gives
$|Z|\simeq B K_\bullet$, by the same degreewise bar argument as in
Proposition~\ref{prop:band}. Lemma~\ref{lem:frames} gives
$B K_\bullet\simeq BG^\circ$. Finally the component homomorphism is
onto in each degree and has kernel $G^\circ$. The fibre sequence
\[
                 BG^\circ\longrightarrow BG\longrightarrow B\pi_0(UG)
\]
identifies the simply connected fibre with the universal cover of
$BG\simeq B_{\TG}$.
\end{proof}

\begin{cor}\label{cor:typereal}
Every $Y$ in the stable range admits a stable realization and a
stationary type $p$ with $\mathcal X(p)\simeq\widetilde{Y(*)}$ and
$\ul{\Gamma_n(p)}\cong\pi_nY$ for all $n\ge2$.
\end{cor}
\begin{proof}
Choose a simplicial profinite presentation of $Y$ and take the
pure vertex theory. Apply Theorems~\ref{th:gamma} and~\ref{th:homology}.
\end{proof}

In particular, if $Y(*)$ is $(n-1)$-connected with $n\ge2$, the
ordinary Hurewicz theorem gives $H_j(p)=0$ for $1\le j<n$ and an
abstract group isomorphism $H_n(p)\cong\Gamma_n(p)$. This comparison
does not require identifying a particular chain map with the
Hurewicz map.

\subsection{Two extension problems on the same boundary}

An $m$-amalgamation problem over $B_0$ is a closed independent
$p$-functor on all proper subsets of an $m$-element set with value
$B_0$ at $\oo$. Amalgamation asks for an extension to the whole
set. Uniqueness asks whether any two such extensions are naturally
isomorphic by an isomorphism equal to the identity at every proper
face. The unrestricted properties in \cite[Definition~1.5]{GKK}
allow the empty face to be any small algebraically closed
$C\supseteq B_0$. Its maps into all faces are part of the functor,
and the added vertices are independent over its image and generic
there. We first take $C=B_0$.

\begin{theorem}[Amalgamation over the smallest base]\label{th:amalg}
For the generic vertex type $p$ and $m\ge3$,
\begin{align*}
  p\text{ has }m\text{-amalgamation over }B_0
   &\quad\Longleftrightarrow\quad \pi_{m-2}(\widetilde{B_{\TG}})=0,\\
  p\text{ has }m\text{-uniqueness over }B_0
   &\quad\Longleftrightarrow\quad \pi_{m-1}(B_{\TG})=0.
\end{align*}
\end{theorem}
\begin{proof}
Fix the support $u$ with $m$ elements. The functor on proper faces
is exactly a map $\partial\Delta^{m-1}\to Y\times Z$ in the coordinates
of Theorem~\ref{th:homology}. The prescribed face restrictions record
all objects and all arrows. A filler gives the top object and the maps
to it. We proved that $Y\times Z$ is Kan and has the homotopy type of
the universal cover. Lemma~\ref{lem:fill} proves the first assertion.

Compare two fillers using the frames of their top lists. On every
proper nonempty face $t$ their arrows to the top differ by the label
\[
                     b_t=h'_{t,u}h_{t,u}^{-1}\in K(t).
\]
If $s\subseteq t$, the common arrow $h_{s,t}$ cancels on the right
in \eqref{eq:transition}, giving $b_s=b_t|_s$. An isomorphism relative
to the boundary is exactly a label $b_u$ with these restrictions,
since its naturality requires $h'_{t,u}=(b_u|_t)h_{t,u}$. Every
compatible family $(b_t)$ can arise in this way. Start with identity
transitions in the first diagram and change only the arrows to the
top in the second, using $b_t$.

Thus uniqueness tests extension of all maps
$\partial\Delta^{m-1}\to K_\bullet$. By Lemma~\ref{lem:frames}
this is a connected Kan complex weakly equivalent to $UG^\circ$.
Lemma~\ref{lem:fill} now tests vanishing of $\pi_{m-2}(UG^\circ)$,
which is $\pi_{m-1}(B_{\TG})$ for $m\ge3$.
\end{proof}

\subsection{Why a larger base removes the obstruction}

The two tests use different targets. Over a larger base, both
extension problems have a direct solution using a vertex in the
base. For the standard polygroupoids of Goodrick, Kim and
Kolesnikov, the corresponding uniqueness statement appears in
\cite[Proposition~4.13(3) of the preprint]{GKK0}. Here the label
group may be any simplicial profinite group. We first have to find
such a vertex even when the parameter first added is imaginary.

\begin{lemma}\label{lem:support}
Every small algebraically closed set $C$ in $\frC^{\eqtag}$ satisfies
$C=\acl(C\cap I)$.
\end{lemma}
\begin{proof}
For $e\in C$ choose a finite set $F$ of vertices minimal under inclusion
with $e\in C_F$. Such a set exists by taking the supports of a finite
real representative of $e$, since all fibres are finite over their
vertices. For any finite vertex sets $F,F'$ one has
\[
                       C_F\cap C_{F'}=C_{F\cap F'} .
\]
Indeed the vertex sets are independent over their intersection,
and independence persists under algebraic closure. An element in
both closures is then independent from itself over the intersection,
hence algebraic there. For $\sigma$ fixing $e$, apply the equality to
$F$ and $\sigma F$. Minimality forces $\sigma F=F$, so every member
of $F$ has finite orbit over $e$. Thus $F\subseteq C\cap I$, giving
the nontrivial inclusion.
\end{proof}

\begin{prop}\label{prop:larger}
For every small algebraically closed $C$ properly containing $B_0$,
all the amalgamation problems for $p$ with empty face $C$ have
solutions, unique up to isomorphism relative to the boundary.
\end{prop}
\begin{proof}
Let $A=C\cap I$. By Lemma~\ref{lem:support}, $A\ne\oo$ and
$C=C_A$. We may make each arrow from $C$ an inclusion. Indeed the
inverse of the given embedding on its image extends to a monster
automorphism fixing $B_0$. Transport the corresponding face by this
automorphism and conjugate the incident arrows. The composites from
the empty face then force every arrow to fix $C$ pointwise. Use the
same choices on any common boundary. We can transport the solution
and any relative isomorphism back along these choices.

Each face now consists of the closure of $A$ and a list of distinct
vertices outside $A$. Using frames that fix $A$ and have trivial
labels, the groups in \eqref{eq:transition} become
\[
 K_A(t)=\{f:E(A\amalg t)\to UG\mid f|_{EA}=1\}.
\]
Here $t$ denotes abstract new vertices disjoint from $A$, and
$K_A(\oo)=1$. Indeed fixing $C$ amounts to fixing $R_A$ by
Lemma~\ref{lem:imag}. Every indicated label extends by retraction.
The same description works for infinite $A$, since each tuple in a
fibre uses only finitely many vertices.

For every nonempty finite $t$, any compatible family of labels on
its proper subsets extends to a label on $t$. It specifies a map on
\[
                \bigcup_{s\subsetneq t} E(A\amalg s)
                   \ \hookrightarrow\ E(A\amalg t).
\]
Prepending a fixed $a\in A$ contracts the union, since it preserves
every term of the union. The target is contractible as well, so this
monomorphism is an acyclic cofibration. Extend into $UG$ by the Kan
condition. The extension remains the identity on $EA$.

To solve the problem on $u$, choose a top list and construct $h_{t,u}$
for $t\subsetneq u$ in order of increasing $|t|$, beginning at
the empty face. Set $h_{u,u}=1$. At the
step for $t$ its required restrictions are
\[
                   h_{t,u}|_s=h_{s,u}h_{s,t}^{-1}
                   \qquad(s\subsetneq t).
\]
On restricting the right side to $r\subseteq s$, both factors
involve $h_{r,s}$, which cancels to give $h_{r,u}h_{r,t}^{-1}$.
Hence the prescriptions agree and the extension just proved supplies
$h_{t,u}$. This constructs a filler. Given two fillers, extend their
compatible differences $b_t$ by the same argument on $u$ to obtain
the required relative isomorphism.
\end{proof}

\begin{cor}\label{cor:unrestricted}
For the generic vertex of $\TG$ and every $n\ge2$ the following are
equivalent, with the unrestricted quantifiers of
\cite[Definition~1.5]{GKK}.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\pi_n B_{\TG}=0$, or equivalently $\Gamma_n(p)=0$.
\item $p$ has $(n+1)$-uniqueness.
\item $p$ has $(n+2)$-amalgamation.
\end{enumerate}
\end{cor}
\begin{proof}
The only possible obstruction is at $B_0$ by
Proposition~\ref{prop:larger}. The universal cover induces isomorphisms
on $\pi_n$ for $n\ge2$, so Theorems~\ref{th:amalg} and~\ref{th:gamma}
give the equivalences.
\end{proof}

There is also a consequence for homology after naming parameters.
If $C\supsetneq B_0$ is small and algebraically closed, let $p_C$
be the nonforking extension of $p$ to $C$. Then
\[
                       \mathcal X(p_C)\simeq * .
\]
Indeed in the proof of Theorem~\ref{th:homology} use lists outside
$A=C\cap I$ and replace $K(t)$ by $K_A(t)$. The maps now fix $C$,
so the same coordinates, quotient and argument with numerical supports
apply. The simplicial group $[q]\mapsto K_A([q])$ has fillers for
every boundary, including in degree zero, by the extension argument
of Proposition~\ref{prop:larger}. It is therefore contractible, as is
its classifying space. In particular $H_j(p_C)=0$ for all $j\ge1$.

The general comparison in \cite[Fact~1.6]{GKK} assumes uniqueness
in lower degrees. Here the proof uses the particular description of
algebraic closures in the vertex theory. It also explains how to
compare the two kinds of boundaries in this paper. Given any stable
$T$, choose a pure vertex realization of $\cB_T$. For $n\ge2$, all
independent model boundaries of $T$ in Corollary~\ref{cor:modelamalg}
admit realizations precisely when the vertex type of the chosen
theory has $(n+2)$-amalgamation. Both assertions test $\pi_n B_T$.

\begin{cor}[Naming an imaginary tuple]\label{cor:imaginary}
Let $c$ be a finite tuple in $\frC^{\eqtag}$ and let $T(c)$ be the
complete theory obtained by naming it in $\TG^{\eqtag}$.
If $c$ is algebraic over $\oo$, forgetting $c$ induces isomorphisms
in every homotopy degree $i\ge2$. Otherwise $B_{T(c)}$ is aspherical.
Both conclusions hold on all ED tests.
\end{cor}
\begin{proof}
In general, if $b$ is a finite tuple algebraic over $a$, the forgetful
functor from models with $(a,b)$ named to models with $a$ named has
unique lifting of arrows from either endpoint. Indeed the type of $b$
over $a$ is isolated by an algebraic formula. Every elementary embedding
maps its finite set of solutions bijectively onto the corresponding
set in the target. On nerves, each simplex thus lifts uniquely once
the lift of any vertex is fixed. This gives a covering on realization
and hence isomorphisms on all higher homotopy groups.

Apply this observation first to algebraic $c$. Passing to imaginaries
itself leaves the category of models equivalent to the original one.
For nonalgebraic $c$ choose a minimal finite vertex set $F$ with
$c\in C_F$ coordinatewise. The proof of Lemma~\ref{lem:support}
applied to the tuple gives $F\subseteq\acl(c)$, and $F\ne\oo$.
After ordering $F$, forget in turn either tuple from the theory
naming $(c,F)$. Both maps induce isomorphisms on higher homotopy
groups. Naming $F$ gives an aspherical space by
Corollary~\ref{cor:params}, so naming $c$ does too.

All these theories are stable. On higher homotopy groups the
forgetful maps commute with evaluation at points. By
Theorem~\ref{th:A} a map that is an isomorphism at the point is
a continuous bijection of the representing profinite groups, hence
a homeomorphism. This gives the claims on every test.
\end{proof}

\subsection{From a single vertex to arbitrary closed faces}

We now allow the singleton objects to be arbitrary small algebraically
closed sets. We use the conventions for stable theories in
\cite[Definitions~1.1--1.8 of the preprint]{GKKbound}. At each
nonempty face the images of the singleton objects must be independent,
as an indexed family, over the image of the empty face. Their union
must generate the face under algebraic closure. We impose both
conditions on solutions as well. For existence we lose nothing by
requiring the latter condition, since we can shrink the top of an
independent solution to this closure. The empty face ranges over all
small algebraically closed sets in $\frC^{\eqtag}$. All arrows,
including those out of the empty face, are partial elementary maps.
Uniqueness requires the existence of an isomorphism of solutions
whose components on all proper faces are identities. We impose no
uniqueness condition on that isomorphism.

\Needspace{6\baselineskip}
\begin{prop}\label{prop:blocks}
For the pure vertex theory $\TG$ and $m\ge3$, $m$-amalgamation for
closed independent diagrams is equivalent to $m$-amalgamation for
$p$ over $B_0$. The same holds for $m$-uniqueness.
\end{prop}

\begin{proof}
The necessity of both conditions follows by taking single vertices.
For the converse, normalize the arrows from the empty face $C_A$ as
in Proposition~\ref{prop:larger}. Here the transporting automorphisms
may act on $B_0$ if the original maps do. After transport every
arrow fixes $C_A$ pointwise.

By Lemma~\ref{lem:support} the singleton objects are closures of $A$
and sets of additional vertices. Represent the latter sets by disjoint
abstract copies $W_i$, one for each index $i\in u$. Write
$W(t)=\coprod_{i\in t}W_i$ for $t\subseteq u$, using $W(\oo)=\oo$.
The singleton maps into a face $t$ give distinct positions for all
members of $W(t)$, by independence. They account for every vertex
outside $A$ in that face, by closedness and trivial geometry. Conversely
disjoint sets of positions give independent closures. Choose frames
using pure permutations fixing $A$, with a reference copy of the
whole family in the monster. All choices involve only small sets.

Consequently the arrows again satisfy \eqref{eq:transition}, with
$K(t)$ replaced by
\[
 \begin{cases}
 \{f:E(A\amalg W(t))\to UG\mid f|_{EA}=1\}, & A\ne\oo,\\
 \Hom_{\sSet}(EW(t),UG^\circ), & A=\oo.
 \end{cases}
\]
At an empty set of positions the group is trivial. This follows from
Lemma~\ref{lem:imag} and extension by retraction for nonempty sets of
vertices. For $A\ne\oo$ the contraction in
Proposition~\ref{prop:larger} still applies, since it only uses a
vertex of $A$. If some $W_i$ is empty, all arrows adding $i$ are
isomorphisms. Take the face opposite $i$ as the top. For a face
containing $i$, first invert the arrow adding $i$ and then map into
that opposite face. Functoriality gives a solution, and in any
solution the arrow from the opposite face to the top is an
isomorphism, giving relative uniqueness.

Suppose then that $A=\oo$ and each $W_i$ is nonempty. Choose
$d_i\in W_i$ and put $D_t=\{d_i:i\in t\}$. In the chosen frames restrict each face to the closure of $D_t$
and its arrows to those closures. The labels restrict to $ED_t$,
giving a problem for single vertices. For every nonempty
$t\subseteq u$ the inclusion
\begin{equation}\label{eq:block}
        ED_t\ \cup\!\!\bigcup_{s\subsetneq t} EW(s)
                         \ \hookrightarrow\ EW(t)
\end{equation}
is an acyclic cofibration. Indeed the retraction sending every vertex
of $W_i$ to $d_i$ admits a natural transformation to the identity on the
indiscrete groupoid on $W(t)$. The homotopy preserves $ED_t$ and
each $EW(s)$ and fixes $ED_t$ pointwise. It therefore retracts both
sides of \eqref{eq:block} onto $ED_t$.

For existence choose a solution on the representatives. Extend its
labels $h_{t,u}$ in order of increasing $|t|$ for proper nonempty
$t$. The required value on $ED_t$ is supplied by that solution.
On $EW(s)$ for $s\subsetneq t$ it is $h_{s,u}h_{s,t}^{-1}$, using
the labels already extended. The overlaps are
\[
 EW(s)\cap EW(s')=EW(s\cap s'),\qquad ED_t\cap EW(s)=ED_s .
\]
The prescriptions agree there by \eqref{eq:transition} and the
choice on the representatives.
The Kan condition for $UG^\circ$ and \eqref{eq:block} extend the
label to $EW(t)$. This gives all maps into a top with positions $W(u)$.

For uniqueness restrict two given solutions to the representatives.
A relative isomorphism there gives a label on $ED_u$ agreeing with
their differences $b_t$ on $ED_t$ for proper $t$, in the notation of
Theorem~\ref{th:amalg}. These differences agree on overlaps. Apply
\eqref{eq:block} at $u$ to extend them to $EW(u)$. The resulting
label is the required relative isomorphism.
\end{proof}

Pastori and Spiga \cite{PS} and Goodrick, Kim and Kolesnikov
\cite[\S4]{GKK0} give examples with a prescribed first failure of
uniqueness. Zander \cite[\S1.3, p.~13]{Zander} asks about infinitely
many successes and failures in a single theory. We use uniqueness
relative to the given boundary throughout.

\Needspace{8\baselineskip}
\begin{cor}[Prescribing the failures]\label{cor:patterns}
For each $J\subseteq\{2,3,\ldots\}$ there is a countable many-sorted
totally categorical theory whose failed uniqueness degrees $m\ge3$
are exactly $J+1$ and whose failed amalgamation degrees $m\ge3$ are
exactly $J+2$. Categoricity here is measured by total cardinality
across the sorts. The same two sets of degrees occur for a single
stationary type in the theory. For finite $J$ a finite language
suffices.
\end{cor}
\begin{proof}
Take the simplicial abelian group
\[
                  G=\prod_{j\in J} K(C_2,j-1)
\]
in the Dold--Kan models. In degree $q$ only factors with $j\le q+1$
can be nontrivial, so every term is finite. Use the pure vertex
construction of Proposition~\ref{prop:realize}. Its ordinary space
$BG$ is simply connected and has nonzero homotopy groups precisely
in the degrees of $J$. For finite $J$ take the $d$-coskeleton with
$d=\max(J\cup\{1\})$ and use the finite truncation as in
Theorem~\ref{th:real}. This includes the trivial group for $J=\oo$.

Theorem~\ref{th:amalg} gives $3$-amalgamation over $B_0$. For $m\ge3$
uniqueness fails precisely when $m-1\in J$, and for $m\ge4$
amalgamation fails precisely when $m-2\in J$. Apply
Proposition~\ref{prop:larger} for the type over larger bases and
Proposition~\ref{prop:blocks} for arbitrary closed independent diagrams.
\end{proof}

For example, take $J=\{4k+2,4k+3:k\ge0\}$. Both properties fail
in degrees $4k+4$ and both hold in degrees $4k+6$. In degree $4k+3$
only uniqueness fails, and in degree $4k+5$ only amalgamation fails.
These are statements about the individual degrees. Requiring success
in all lower degrees as well would give a different question.

\subsection{The tetrahedron and the fourth homology group}

\begin{example}\label{ex:hfour}
Let $G=N_\bullet C_2$, the nerve of the abelian group $C_2$.
Maps $EI\to UG$ are functors to the one-object group $C_2$.
They assign to an arrow $i\to j$ a difference $u(j)-u(i)$ and
hence amount to vertex functions modulo constants. This recovers
the category in Proposition~\ref{prop:band}. In particular
$B_{\TG}\simeq K(C_2,2)$. Theorems~\ref{th:gamma} and~\ref{th:homology}
give
\[
 \Gamma_2(p)\cong H_2(p)\cong C_2,\qquad
 \Gamma_4(p)=0,\qquad H_4(p)\cong\Z/4.
\]
For the last calculation use $H_4(K(A,2);\Z)\cong\Gamma_{\rm W}(A)$,
Whitehead's universal quadratic group \cite[Proposition~1.1]{MMO}.
For $C_2$ its generator satisfies $4\gamma(1)=\gamma(2)=0$.
The map $C_2\to\Z/4$ sending $0$ to $0$ and $1$ to $1$ is quadratic,
since its cross effect is $2xy$ modulo four. Thus the generator has
order four.

Where does the lower amalgamation hypothesis fail? In
\eqref{eq:transition} we have $K(t)=C_2^t/C_2$. Singleton groups
are trivial, an edge has group $C_2$, and the three restrictions
of a triangle label form an arbitrary even triple. On the boundary
of a tetrahedron $u$ put $h_{e,\tau}=1$ at a single incidence
of an edge $e$ and a triangle $\tau$, and put zero at all other
incidences. All lower restrictions agree. A filler would give
\[
                   h_{e,u}=h_{\tau,u}|_e+h_{e,\tau}.
\]
Sum over the twelve incidences. Each edge occurs twice and the
three restrictions from each triangle sum to zero, giving $0=1$.
Thus $4$-amalgamation fails.

More precisely the only obstruction is parity. Regard the twelve
incidences as vertices of a graph, joining two when they have the
same edge or the same triangle. Each adjacent pair can be toggled
by changing one edge label or one triangle label in the proposed
filler. The graph is connected, so toggling along a path changes
just its two endpoints. These changes generate all even vectors.
Exactly $2^{11}$ patterns extend. The six edge and four triangle
labels have $2^6\cdot4^4$ possible assignments, and their map to the
patterns is linear. Hence each even pattern has eight assignments.
\end{example}

\section{What families remember about homotopy operations}\label{sec:distinguish}

Which part of the condensed space could we reconstruct from $B_T$
and the topologies of its homotopy groups? There are three separate
issues. The Postnikov invariant may already distinguish two ordinary
spaces. The topology on a group can vary while the ordinary space
stays fixed. Even if both the ordinary space and the isomorphism
class of every profinite group are fixed, a subgroup singled out by
a homotopy operation can still carry different topologies.

\subsection{A nonzero Postnikov invariant at every finite level}\label{sec:cocycle}

Fix a prime $p$ and put $A_s=\Z/p^s$, $P_s=A_s^3$ for $s\ge1$.
Give the coefficients the trivial action. The three coordinate
$1$-cocycles on $P_s$ have normalized cup product
\[
                    c_s(x,y,z)=x_1 y_2 z_3\in A_s.
\]
In the model $K(A_s,3)_m=Z^3(\Delta^m;A_s)$ of normalized simplicial
cocycles, restriction of $c_s$ to each bar simplex defines a
map $k_s:BP_s\to K(A_s,3)$. Reduction commutes strictly with these
maps. Let $Y_s$ be the homotopy fibre of $k_s$ at zero. Each $Y_s$
is a connected $\pi$-finite $2$-type. Write $A=\Z_p$, $P=A^3$.
By \eqref{eq:strictBG}, \eqref{eq:EMlimit} and commutation of limits,
\[
    Y=\lim_s\Delta Y_s
       \simeq\operatorname{fib}\bigl(B\ul P\xrightarrow{k}K(\ul A,3)\bigr).
\]
The long exact sequence gives $\pi_1Y=\ul P$, $\pi_2Y=\ul A$ and
no higher groups. The action is trivial since the fibration is
pulled back from the based path fibration of $K(\ul A,3)$.

The class of $k$ is visible at ordinary points. Restrict along
$\Z^3\hookrightarrow P$ and let $e_i$ denote the standard generators.
The alternating bar chain
\begin{equation}\label{eq:barcycle}
 z=\sum_{\sigma\in\mathfrak S_3}\operatorname{sgn}(\sigma)
      [e_{\sigma(1)}\mid e_{\sigma(2)}\mid e_{\sigma(3)}]
\end{equation}
is an integral cycle. The middle faces cancel under adjacent
transpositions by commutativity, and the end faces cancel under
cyclic permutation. Only the identity permutation contributes to
the evaluation of $c_s$. Its value is $1$ for every $s$, so the
invariant cannot become zero even after a change of coordinates on
the homotopy groups. Thus $Y(*)$ differs from the ordinary space
of the split product $B\ul P\times K(\ul A,2)$.

Both condensed spaces have countable one-sorted $\omega$-stable
realizations by Theorem~\ref{th:class}. To keep the same $2$-type
and obtain nonzero groups in every higher degree, replace $Y_s$ by
$Y_s\times\prod_{j=3}^{s}K(C_p,j)$ with projection on the old
factors as $s$ decreases, where $C_p=\Z/p$. This is still an
inverse sequence of connected $\pi$-finite stages.

\subsection{Two topologies on one abstract module}\label{sec:modules}

For a profinite abelian group $A$ let $K_{\rm s}(A,r)$ be the
Dold--Kan simplicial group for the complex with $A$ in degree $r$
and zero elsewhere. Its terms are finite powers of $A$. Taking
$G=K_{\rm s}(A,r)$ for $r\ge1$ in \eqref{eq:cover} gives
\begin{equation}\label{eq:EM}
         B_{\TG}\simeq K(A_{\rm abs},r+1),\qquad
         \cB_{\TG}\simeq K(\ul A,r+1),
\end{equation}
where $A_{\rm abs}$ forgets the topology. The next example uses
the ultrafilter splitting in the proof of \cite[Lemma~3.3 of the preprint]{Kiehlmann},
keeping track also of scalar multiplication.

Fix a prime $\ell$ and write
\[
  D_\ell=\Z_\ell,\qquad U=\prod_{m\ge1}\Z/\ell^m,\qquad
  P=U^\N,\qquad Q=P\times D_\ell .
\]
\Needspace{6\baselineskip}
\begin{lemma}\label{lem:modules}
The profinite groups $P,Q$ are isomorphic as abstract $D_\ell$-modules
and have different topological isomorphism types.
\end{lemma}
\begin{proof}
The residue maps embed $D_\ell$ diagonally in $U$. Choose a
nonprincipal ultrafilter on the positive integers. For $u\in U$,
define $b(u)$ modulo $\ell^k$ by the ultralimit of $u_m\bmod\ell^k$
for $m\ge k$. Finite targets make these values compatible in $k$
and linear over $D_\ell$. Thus $b:U\to D_\ell$ is an abstract
linear retraction. Shifting a countable product now gives
\[
       P\cong(\ker b)^\N\times D_\ell^\N
        \cong(\ker b)^\N\times D_\ell^\N\times D_\ell\cong Q .
\]
Elements of finite support in the individual finite cyclic factors
are torsion and dense in $P$. In $Q$ the closure of the torsion
subgroup is $P\times\{0\}$, since $D_\ell$ is torsion-free.
\end{proof}

By \eqref{eq:EM} the two ordinary spaces are equivalent and their
condensed homotopy groups in degree $r+1$ are different. We next
put \emph{both} summands in a single coefficient group. This makes
the groups in every degree the same. A Whitehead product will
select one of the summands.

\subsection{The topology of the Whitehead image}

Fix $r\ge1$ and put $V=P\oplus Q$. Let $e_P,e_Q$ be the projections
onto the indicated summands, viewed as endomorphisms of $V$.

\Needspace{9\baselineskip}
\begin{theorem}\label{th:wh}
There are two totally categorical theories in countable many-sorted
languages with equivalent $r$-connected ordinary spaces. Their only
nonzero condensed homotopy groups are, in each case,
\[
              \pi_{r+1}\cong\ul{V\oplus D_\ell},\qquad
              \pi_{2r+1}\cong\ul V .
\]
Their condensed classifying spaces are inequivalent.
\end{theorem}

\begin{proof}
The construction uses a central extension. Its commutator will take
values in $eV$, for $e=e_P$ or $e_Q$, and a single mixed product will
give every element of that subgroup. For a related calculation of
Samelson and Whitehead products when $r=1$ with free abelian groups
of finite rank, see Rezk \cite[Propositions~6.8 and~6.9 of the
preprint]{Rezk}. Here the topology of the image of the pairing
will distinguish the spaces.

Let $S^r=\Delta^r/\partial\Delta^r$ and let $L=\widetilde{\Z}[S^r]$
be its reduced free simplicial abelian group. For any profinite abelian
group $A$ put
\[
    L(A)=A\otimes_\Z L,\qquad
    M(A)=A\otimes_\Z L\otimes_\Z L,
\]
with tensors taken degreewise. These are finite powers of $A$ in
each degree, with the product topology. Pairs of nonbasepoint simplices
identify the second group with
$A\otimes_\Z\widetilde{\Z}[S^r\wedge S^r]$. The associated normalized
complexes are the reduced chains of the sphere and its smash square
with coefficients in $A$. The only homotopy groups are $A$ in
degree $r$ and $A$ in degree $2r$, respectively. These are topological
identifications. Multiplying a fixed integral fundamental cycle by
the variable coefficient gives a continuous map to the cycle group
and hence to the Moore quotient. Here one may pass from normalized
chains modulo degeneracies to Moore chains by the usual normalization
projection, a finite sum of simplicial operators in each degree.
The induced continuous bijection from $A$ to the quotient is a
homeomorphism by compactness.

On the simplicial profinite set $L(V)\times L(D_\ell)\times M(V)$
give $G(e)$ the multiplication
\begin{align*}
 (x,y,z)(x',y',z')&=(x+x',y+y',z+z'+\beta_e(x,y')),\\
 \beta_e(a\otimes u,d\otimes w)&=d\,e(a)\otimes u\otimes w.
\end{align*}
Extend the second formula bilinearly. It respects all simplicial
operators and is continuous in the finite-power coordinates.
Bilinearity gives associativity, and the inverse is
$(-x,-y,-z+\beta_e(x,y))$. As a pointed simplicial set $G(e)$ is
the same product for either $e$. Its homotopy groups in positive
degrees are computed using this product, since the group law on
homotopy classes agrees with the intrinsic loop law. The same
calculation holds on continuous families. Thus
Proposition~\ref{prop:BG} gives the groups stated in the theorem.

An abstract linear isomorphism $P\to Q$ from Lemma~\ref{lem:modules}
and its inverse exchange the summands of $V$, conjugating $e_P$ to
$e_Q$. Apply this exchange on the first and third factors and the
identity on the second. We obtain an isomorphism of the underlying
simplicial groups, and hence an ordinary equivalence of their
classifying spaces. All terms are second countable, so the pure
vertex theories have the asserted categoricity by
Proposition~\ref{prop:realize}.

To distinguish the condensed spaces, consider the subgroup of
$\pi_{2r+1}BG(e)$ generated by Whitehead products of classes in
$\pi_{r+1}BG(e)$. Under loop adjunction these products correspond,
up to the common convention for signs, to Samelson products in
$\pi_r(UG(e))$ \cite{Samelson,SamelsonLoops}. The commutator has
only a central coordinate, given by
\[
                       \beta_e(x,y')-\beta_e(x',y).
\]
It takes values in $M(eV)$, a direct summand of $M(V)$. Thus the
subgroup in question is contained in $eV$.

For the reverse inclusion represent $(a,0)$ and $(0,1)$ by maps
from $S^r$ into the first and second factors, sending the fundamental
simplex to the generator with coefficient $a$ and $1$, respectively.
The commutator descends to the map
\[
                   S^r\wedge S^r\longrightarrow M(V)
\]
assigning coefficient $e(a)$ to each generating pair. Extend this
map linearly to the reduced free simplicial abelian group on the
smash product. On normalized chains it takes the shuffle of the two fundamental cycles to that
same fundamental cycle with coefficient $e(a)$. With this orientation
the Samelson pairing is
\begin{equation}\label{eq:pairing}
     \big[(a,d),(a',d')\big]=d'e(a)-(-1)^{r^2}d\,e(a').
\end{equation}
The switch of the two spheres accounts for the sign in the second
term. In particular the mixed product gives $e(a)$ with no factor of
two, also when $\ell=2$. The subgroup generated by the products is
exactly the closed summand $eV$.

A condensed equivalence would induce an ordinary equivalence preserving
Whitehead products and at the same time a topological isomorphism on
each homotopy group. The ordinary spaces are simply connected, so
there is no ambiguity from changing basepoints. Restricting the
isomorphism in degree $2r+1$ would give a topological group isomorphism
$P\cong Q$, contrary to Lemma~\ref{lem:modules}.
\end{proof}

Already $r=1$ suffices. One needs only the ordinary product
$\pi_2\times\pi_2\to\pi_3$ and the topology induced on the subgroup
it generates.

\Needspace{22\baselineskip}
\begin{cor}\label{cor:continuum}
For each $r\ge1$ there are $2^{\aleph_0}$ pairwise inequivalent
condensed classifying spaces of countable many-sorted totally
categorical theories, with the same $r$-connected ordinary homotopy
type and isomorphic profinite homotopy groups in every degree.
Only degrees $r+1$ and $2r+1$ are nonzero.
\end{cor}
\begin{proof}
Make the construction simultaneously at the set $\mathcal L$ of
all primes. Put
\[
     D=\prod_{\ell\in\mathcal L}\Z_\ell,\qquad
     W=\prod_{\ell\in\mathcal L}(P_\ell\oplus Q_\ell).
\]
For $J\subseteq\mathcal L$ define a continuous $D$-linear projection
$e_J$ onto $Q_\ell$ when $\ell\in J$ and onto $P_\ell$ otherwise.
Use $D,W,e_J$ in place of $D_\ell,V,e$. The terms remain second
countable. For two subsets the abstract exchanges on the coordinates
of their symmetric difference give an isomorphism of ordinary
simplicial groups. The underlying pointed simplicial profinite sets
are independent of $J$, giving the same condensed groups in every
degree.

The mixed product in \eqref{eq:pairing} with $1\in D$ gives all of
$e_J W$ at once. In this subgroup the $\ell$-factor is intrinsic.
It is the largest closed pro-$\ell$ subgroup, since the projection of
any such subgroup to a pro-$q$ factor is trivial for $q\ne\ell$.
Torsion is dense in this factor exactly when $\ell\notin J$.
Thus the topology on the subgroup generated by Whitehead products
recovers $J$. Now apply Proposition~\ref{prop:realize}.
\end{proof}

The following table compares pairs of constructions. The middle
column of answers records just the isomorphism classes of the
profinite groups, with no requirement on the maps between degrees.

\begin{center}
\small
\begin{tabular}{lccc}
\toprule
Construction & Same $B_T$ & Same groups $\pi_n\cB_T$ & Same $\cB_T$\\
\midrule
Split and twisted $2$-types (\S\ref{sec:cocycle}) & No & Yes & No\\
Coefficient topologies (\S\ref{sec:modules}) & Yes & No & No\\
Whitehead images (Corollary~\ref{cor:continuum}) & Yes & Yes & No\\
Vertex theories (Corollary~\ref{cor:divides}) & Yes & Yes & Yes\\
\bottomrule
\end{tabular}
\end{center}

The third row singles out the compatibility that fails. No equivalence
of the two ordinary spaces can act by homeomorphisms on all their
homotopy groups.

\section{Reconstruction and further questions}\label{sec:scope}

There are two choices in the construction worth separating. We choose
a theory realizing a space, and within that theory we choose a type.
Neither choice can be recovered from the space in general.

Take $G=1$ in \eqref{eq:cover}. The pure infinite set and the dense
linear order without endpoints both give the terminal condensed space.
Their model categories cannot be equivalent. Every infinite set has
an automorphism of order two. An increasing automorphism that moves
a point continues to move it strictly in the same direction under
iteration. Since the model categories are the categories of set-points
of the classifying topoi of the Morleyizations, the topoi cannot be
equivalent either. The full condensed category of points considered
in \cite{MY} retains the morphisms used in this distinction.

Even within a stable theory a stationary type may miss a sphere.
Take disjoint sorts for a pure infinite set and the groupoid of
Proposition~\ref{prop:band} with $A=C_2$, with no relations between
the two structures. The model category is a product, so $B_T\simeq
K(C_2,2)$. For every finite list $F$ in the pure sort we have
$\acl(F)=\dcl(F)$. To see this, the groupoid has trivial Lascar group,
so every automorphism of that factor is a product of model stabilizers.
Extended by the identity on the pure sort, each fixes a model containing
$F$. For a pure permutation $\sigma$ fixing $F$, choose small infinite
sets $U,V$ in the pure sort containing $F$ with
$V\cap(U\cup\sigma U)=F$. Extend $\sigma|_U$ and $\id_V$ to a
permutation $\tau$. Then $\tau$ fixes $V$ and $\tau^{-1}\sigma$
fixes $U$. After extension by the identity on the groupoid, each
factor fixes a model containing $F$, hence fixes $\acl(F)$ pointwise.
This proves the equality even for imaginaries.

For the generic type of the pure sort the closure of two vertices is
therefore already definable over the union of their singleton closures.
Thus $\Gamma_2=0$, although the groupoid contributes a nonzero sphere.

\Needspace{7\baselineskip}
Three questions arise from the proofs.

\smallskip
\noindent\emph{Beyond stability.}
Which second homotopy groups occur for simple theories, and which
occur for NIP theories? Corollary~\ref{cor:divides} gives all profinite
abelian groups in both cases. For arbitrary complete theories
Proposition~\ref{prop:arbitrary} still constrains the fundamental
group, while the cyclic order shows that countably infinite second
groups have to be considered.

\smallskip
\noindent\emph{Naming parameters.}
In the pure vertex construction even a single nonalgebraic imaginary
suffices to make the classifying space aspherical
(Corollary~\ref{cor:imaginary}). Which stable theories admit an
infinite definable sort such that
naming any nonempty finite list of distinct elements in it makes the
classifying space aspherical? Proposition~\ref{prop:range} gives a
finite-degree version of the question. In degree two the precise
obstruction to computing from the marked algebraic closures is the
subgroup contributed by the singly marked spaces.

\smallskip
\noindent\emph{Finite signatures.}
Which connected spaces with finite homotopy groups in every degree
admit a totally categorical realization in a finite language?
Theorem~\ref{th:real} handles every truncated example. There is
a counting obstruction in general. Up to renaming symbols there
are only countably many totally categorical theories in finite
languages, by quasi-finite axiomatizability
\cite[\S5.1, pp.~296--297]{HrGeom}. The spaces
$\prod_{j\in J} K(C_2,j)$ for $J\subseteq\{2,3,\ldots\}$ have
pairwise distinct homotopy types, since their nonzero homotopy
groups recover $J$. Thus at most countably many of these continuum many spaces admit
such a realization. The counting argument leaves open the specific
case $J=\{2,3,\ldots\}$. Our construction then uses torsors over
tuples of unbounded length. Can finitely many relations on a single structure
encode all these independent choices?

\clearpage
\appendix
\section{Finite calculations}\label{sec:checks}

The file \texttt{verify\_homotopy.py} uses the Python~3 standard
library. It computes the following finite examples directly from
the face maps.

\subsection{Twists on the triangle and the tetrahedron}

For the four triangles of Section~\ref{sec:review}, restrict to
three indices in $I$ and their six images in $J$. Normalize each
twist by subtracting its first entry. Each of the six quotient
edges occurs twice and the four differences of lifts are $0,0,0,1$
for $a=1$ in $C_2$. For Example~\ref{ex:hfour}, enumerate all $2^6$
edge labels and $4^4$ choices of triangle labels. The resulting
twelve-entry vectors are all $2^{11}$ even vectors, each with
multiplicity eight. More generally, for $G=N_\bullet C_m$ and
$|F|=n$ a normalized label is a vertex function with first value
zero. Delete a vertex and renormalize for each face map. Enumerating
\eqref{eq:L} and \eqref{eq:N} for $2\le m,n\le5$ gives $N_F=0$
throughout, with $|L_F|=m$ for $n=2$ and $|L_F|=1$ for $n>2$.

\subsection{Normalized integral chains}

In the model $K(C_2,2)_j=Z^2(\Delta^j;C_2)$ choose the $\binom{j}{2}$
bits $b_{ik}$ on triangles $(0,i,k)$ with $0<i<k\le j$. On
$(i,k,l)$ with $0<i<k<l$ the cocycle condition forces
$b_{ik}+b_{il}+b_{kl}$. These values satisfy all remaining tetrahedron
relations, since each bit occurs twice. Discard the images of the
adjacent degeneracies, which repeat a vertex and give zero on collapsed
triangles. The remaining simplices form the basis of the normalized
integral chain group $C^{\rm norm}_j$. For $d_j$ take the alternating sum of
restrictions, omitting degenerate faces. Integer row and column
operations after checking $d_jd_{j+1}=0$ give the Smith data
\begin{center}
\begin{tabular}{lrrrrrr}
\toprule
Degree $j$ & 0 & 1 & 2 & 3 & 4 & 5\\ \midrule
Rank of $C^{\rm norm}_j$ & 1 & 0 & 1 & 4 & 41 & 768\\
Rank of $d_j$ & 0 & 0 & 0 & 1 & 3 & 38\\
Nonunit nonzero invariant factors of $d_j$ & -- & -- & -- & 2 & -- & 4\\
\bottomrule
\end{tabular}
\end{center}
The sequence $0\to H_j\to\operatorname{coker}d_{j+1}\to\im d_j\to0$
splits because the image is free. Thus $H_j$ inherits the torsion of
the cokernel and has rank
$\operatorname{rank}C^{\rm norm}_j-\operatorname{rank}d_j-\operatorname{rank}d_{j+1}$.
In particular $H_2\cong\Z/2$ and $H_4\cong\Z/4$.

\subsection{The bar pairing}

Reduce the generators in \eqref{eq:barcycle} modulo
$m=2,3,4,8,9,25,27$. For each modulus the integral bar boundary
is zero, and the pairing with $x_1y_2z_3$ is $1$ modulo $m$.
The program evaluates the coboundary on all quadruples in
$(\Z/2)^3$ and on a specified six-element subset of $(\Z/m)^3$
for each larger modulus. The cup product argument in
Section~\ref{sec:cocycle} proves the identity for all inputs.

\clearpage
\printbibliography[heading=bibintoc]

@misc{BH,
  author     = {Barwick, Clark and Haine, Peter},
  title      = {Pyknotic objects, {I}. Basic notions},
  year       = {2019},
  eprinttype = {arxiv},
  eprint     = {1904.09966}
}

@book{BK,
  author    = {Bousfield, A. K. and Kan, D. M.},
  title     = {Homotopy Limits, Completions and Localizations},
  series    = {Lecture Notes in Mathematics},
  number    = {304},
  publisher = {Springer},
  year      = {1972},
  doi       = {10.1007/978-3-540-38117-4}
}

@article{CCY,
  author       = {Campion, Tim and Cousins, Greg and Ye, Jinhe},
  title        = {Classifying spaces and the {Lascar} group},
  journaltitle = {J. Symbolic Logic},
  volume       = {86},
  number       = {4},
  year         = {2021},
  pages        = {1396--1431},
  doi          = {10.1017/jsl.2021.74},
  eprinttype   = {arxiv},
  eprint       = {1808.04915v2}
}

@article{AEC,
  author       = {Campion, Tim and Ye, Jinhe},
  title        = {Homotopy types of abstract elementary classes},
  journaltitle = {J. Pure Appl. Algebra},
  volume       = {225},
  number       = {5},
  year         = {2021},
  eid          = {106461},
  doi          = {10.1016/j.jpaa.2020.106461},
  eprinttype   = {arxiv},
  eprint       = {1909.07965}
}

@article{CY,
  author       = {Campion, Tim and Ye, Jinhe},
  title        = {Non-trivial higher homotopy of first-order theories},
  journaltitle = {J. Symbolic Logic},
  volume       = {91},
  number       = {1},
  year         = {2026},
  pages        = {230--236},
  doi          = {10.1017/jsl.2024.3}
}

@article{CLPZ,
  author       = {Casanovas, Enrique and Lascar, Daniel and Pillay, Anand and Ziegler, Martin},
  title        = {{Galois} groups of first order theories},
  journaltitle = {J. Math. Log.},
  volume       = {1},
  number       = {2},
  year         = {2001},
  pages        = {305--319},
  doi          = {10.1142/S0219061301000119}
}

@misc{Forking,
  author = {Chernikov, Artem},
  title  = {Lecture notes on forking},
  year   = {2012},
  note   = {\href{https://www.math.ucla.edu/~chernikov/teaching/ForkingLyon2012/ForkingLectures.pdf}{Lyon lectures}}
}

@article{Ellis,
  author       = {Ellis, Graham J.},
  title        = {Spaces with finitely many non-trivial homotopy groups all of which are finite},
  journaltitle = {Topology},
  volume       = {36},
  number       = {2},
  year         = {1997},
  pages        = {501--504},
  doi          = {10.1016/0040-9383(96)00023-7}
}

@article{Gleason,
  author       = {Gleason, Andrew M.},
  title        = {Projective topological spaces},
  journaltitle = {Illinois J. Math.},
  volume       = {2},
  number       = {4A},
  year         = {1958},
  pages        = {482--489},
  doi          = {10.1215/ijm/1255454110}
}

@book{GJ,
  author    = {Goerss, Paul G. and Jardine, John F.},
  title     = {Simplicial Homotopy Theory},
  series    = {Progress in Mathematics},
  number    = {174},
  publisher = {Birkh\"auser},
  year      = {1999},
  doi       = {10.1007/978-3-0348-8707-6}
}

@article{GKK0,
  author       = {Goodrick, John and Kim, Byunghan and Kolesnikov, Alexei},
  title        = {Type-amalgamation properties and polygroupoids in stable theories},
  journaltitle = {J. Math. Log.},
  volume       = {15},
  number       = {1},
  year         = {2015},
  eid          = {1550004},
  doi          = {10.1142/S021906131550004X},
  eprinttype   = {arxiv},
  eprint       = {1404.1525}
}

@article{GKK,
  author       = {Goodrick, John and Kim, Byunghan and Kolesnikov, Alexei},
  title        = {Homology groups of types in stable theories and the {Hurewicz} correspondence},
  journaltitle = {Ann. Pure Appl. Logic},
  volume       = {168},
  number       = {9},
  year         = {2017},
  pages        = {1710--1728},
  doi          = {10.1016/j.apal.2017.03.007},
  eprinttype   = {arxiv},
  eprint       = {1412.3864v2}
}

@misc{Haine,
  author     = {Haine, Peter J.},
  title      = {Classifying anima of condensed {$\infty$}-categories of points},
  year       = {2026},
  eprinttype = {arxiv},
  eprint     = {2602.21330}
}

@thesis{Haykazyan,
  author      = {Haykazyan, Levon},
  title       = {Aspects of Nonelementary Stability Theory},
  type        = {DPhil thesis},
  institution = {University of Oxford},
  year        = {2016},
  note        = {\href{https://ora.ox.ac.uk/objects/uuid:940cd0bf-e4bb-4074-a521-d3c139d16743}{Oxford Research Archive}}
}

@misc{Kaminski,
  author     = {Kaminski, Amos},
  title      = {Derived {Stone} embedding},
  year       = {2026},
  eprinttype = {arxiv},
  eprint     = {2410.24077v3}
}

@article{Kiehlmann,
  author       = {Kiehlmann, Jonathan A.},
  title        = {Classifications of countably-based abelian profinite groups},
  journaltitle = {J. Group Theory},
  volume       = {16},
  number       = {1},
  year         = {2013},
  pages        = {141--157},
  doi          = {10.1515/jgt-2012-0024},
  eprinttype   = {arxiv},
  eprint       = {1101.3005v3}
}

@article{KPR,
  author       = {Krupi\'nski, Krzysztof and Pillay, Anand and Rzepecki, Tomasz},
  title        = {Topological dynamics and the complexity of strong types},
  journaltitle = {Israel J. Math.},
  volume       = {228},
  number       = {2},
  year         = {2018},
  pages        = {863--932},
  doi          = {10.1007/s11856-018-1780-3},
  eprinttype   = {arxiv},
  eprint       = {1510.00340v2}
}

@book{HTT,
  author    = {Lurie, Jacob},
  title     = {Higher Topos Theory},
  series    = {Annals of Mathematics Studies},
  number    = {170},
  publisher = {Princeton University Press},
  year      = {2009},
  doi       = {10.1515/9781400830558}
}

@misc{MY,
  author     = {Mair, Catrin and Ye, Lingyuan},
  title      = {Conceptual completeness and exodromy},
  year       = {2026},
  eprinttype = {arxiv},
  eprint     = {2612.03942}
}

@book{May,
  author    = {May, J. Peter},
  title     = {Simplicial Objects in Algebraic Topology},
  series    = {Van Nostrand Mathematical Studies},
  number    = {11},
  publisher = {Van Nostrand},
  year      = {1967}
}

@article{McClure,
  author       = {McClure, James E.},
  title        = {On semisimplicial sets satisfying the {Kan} condition},
  journaltitle = {Homology Homotopy Appl.},
  volume       = {15},
  number       = {1},
  year         = {2013},
  pages        = {73--82},
  doi          = {10.4310/HHA.2013.v15.n1.a4},
  eprinttype   = {arxiv},
  eprint       = {1210.5650}
}

@misc{MMO,
  author     = {Mirzaii, Behrooz and Mokari, Fatemeh Yeganeh and Carbajal Ordinola, David M.},
  title      = {The third homology of stem-extensions and {Whitehead}'s quadratic functor},
  year       = {2022},
  eprinttype = {arxiv},
  eprint     = {2007.11177v2}
}

@incollection{Quick,
  author    = {Quick, Gereon},
  title     = {Some remarks on profinite completion of spaces},
  booktitle = {Galois--Teichm\"uller Theory and Arithmetic Geometry},
  editor    = {Nakamura, Hiroaki and Pop, Florian and Schneps, Leila and Tamagawa, Akio},
  series    = {Advanced Studies in Pure Mathematics},
  number    = {63},
  publisher = {Mathematical Society of Japan},
  year      = {2012},
  pages     = {413--448},
  doi       = {10.2969/aspm/06310413}
}

@incollection{Quillen,
  author    = {Quillen, Daniel},
  title     = {Higher algebraic {$K$}-theory {I}},
  booktitle = {Algebraic {$K$}-Theory {I}. Higher {$K$}-Theories},
  editor    = {Bass, Hyman},
  series    = {Lecture Notes in Mathematics},
  number    = {341},
  publisher = {Springer},
  year      = {1973},
  pages     = {85--147},
  doi       = {10.1007/BFb0067053}
}

@article{Samelson,
  author       = {Samelson, Hans},
  title        = {A connection between the {Whitehead} and the {Pontryagin} product},
  journaltitle = {Amer. J. Math.},
  volume       = {75},
  number       = {4},
  year         = {1953},
  pages        = {744--752},
  doi          = {10.2307/2372549}
}

@article{SamelsonLoops,
  author       = {Samelson, Hans},
  title        = {Groups and spaces of loops},
  journaltitle = {Comment. Math. Helv.},
  volume       = {28},
  year         = {1954},
  pages        = {278--287},
  doi          = {10.1007/BF02566934}
}

@book{Shelah,
  author    = {Shelah, Saharon},
  title     = {Classification Theory and the Number of Nonisomorphic Models},
  edition   = {2},
  series    = {Studies in Logic and the Foundations of Mathematics},
  number    = {92},
  publisher = {North-Holland},
  year      = {1990}
}

@incollection{Hart,
  author    = {Hart, Bradd},
  title     = {Stability theory and its variants},
  booktitle = {Model Theory, Algebra, and Geometry},
  editor    = {Haskell, Deirdre and Pillay, Anand and Steinhorn, Charles},
  series    = {MSRI Publications},
  number    = {39},
  publisher = {Cambridge University Press},
  year      = {2000},
  pages     = {131--150},
  doi       = {10.1017/9781009701464.007}
}

@article{GKKbound,
  author       = {Goodrick, John and Kim, Byunghan and Kolesnikov, Alexei},
  title        = {Amalgamation functors and boundary properties in simple theories},
  journaltitle = {Israel J. Math.},
  volume       = {193},
  number       = {1},
  year         = {2013},
  pages        = {169--207},
  doi          = {10.1007/s11856-012-0087-z},
  eprinttype   = {arxiv},
  eprint       = {1006.4410}
}

@article{GKKtwo,
  author       = {Goodrick, John and Kim, Byunghan and Kolesnikov, Alexei},
  title        = {Homology groups of types in model theory and the computation of {$H_2(p)$}},
  journaltitle = {J. Symbolic Logic},
  volume       = {78},
  number       = {4},
  year         = {2013},
  pages        = {1086--1114},
  doi          = {10.2178/jsl.7804040},
  eprinttype   = {arxiv},
  eprint       = {1105.2921}
}

@inproceedings{HrGeom,
  author    = {Hrushovski, Ehud},
  title     = {Geometric model theory},
  booktitle = {Proceedings of the International Congress of Mathematicians, Berlin, 1998},
  volume    = {I},
  series    = {Doc. Math. Extra Vol.},
  year      = {1998},
  pages     = {281--302},
  doi       = {10.4171/DMS/1-1/7}
}

@article{PS,
  author       = {Pastori, Elisabetta and Spiga, Pablo},
  title        = {Failure of {$n$}-uniqueness: a family of examples},
  journaltitle = {Math. Logic Quart.},
  volume       = {57},
  year         = {2011},
  pages        = {133--148},
  doi          = {10.1002/malq.200910127}
}

@article{Rezk,
  author       = {Rezk, Charles},
  title        = {Looijenga line bundles in complex analytic elliptic cohomology},
  journaltitle = {Tunisian J. Math.},
  volume       = {2},
  number       = {1},
  year         = {2020},
  pages        = {1--42},
  doi          = {10.2140/tunis.2020.2.1},
  eprinttype   = {arxiv},
  eprint       = {1608.03548v2}
}

@thesis{Zander,
  author      = {Zander, Tim},
  title       = {Higher Amalgamation and Finite Covers},
  type        = {PhD thesis},
  institution = {University of East Anglia},
  year        = {2016},
  addendum    = {\href{https://ueaeprints.uea.ac.uk/id/eprint/63347/}{UEA ePrints}}
}
\end{document}